\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[hmargin=22mm,top=21mm,bottom=20mm,headheight=13pt,headsep=12pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,lmodern,microtype,booktabs,fancyvrb,tikz}
\usetikzlibrary{arrows.meta}
\usepackage{xcolor}
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {.5\linespacing\@plus.7\linespacing}{.25\linespacing}{\normalfont\bfseries}}
\makeatother
\usepackage[unicode,colorlinks=true,linktoc=all,linkcolor=red!82!black,
 citecolor=blue,urlcolor=blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Qiyue Tang},pdftitle={Obstructions to Categorifying Cluster Algebras: Additive, Triangulated, Frobenius, Extriangulated, and Quantum Additive Cases}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[lemma]{Definition}
\newtheorem{example}[lemma]{Example}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\diag}{diag}
\newcommand{\C}{\mathcal C}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathcal H}
\newcommand{\T}{\mathbb T}
\newcommand{\A}{\mathcal A}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\op}{\mathrm{op}}
\newcommand{\ox}{\otimes}
\newcommand{\iso}{\simeq}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Obstructions to categorifying cluster algebras]{Obstructions to Categorifying Cluster Algebras:\\ Additive, Triangulated, Frobenius, Extriangulated,\\ and Quantum Additive Cases}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}}
\date{January 1, 2027}
\begin{document}

\begin{abstract}
We construct coefficient-free skew-symmetrizable cluster algebras which admit no additive categorification by exchange pairs, even with infinite-dimensional morphism spaces. This answers the exchange-pair version of a question of Fu, Geng and Liu (2018) in the negative. The examples exclude triangulated, Frobenius and extriangulated realizations by such pairs, as well as their quantum analogues with principal coefficients. We also give a skew-symmetric example of rank three which admits no cluster structure in the sense of Grabowski and Pressland. Finally, we give two obstructions to quantum cluster characters defined by counting subobjects.
\end{abstract}
\maketitle
\markboth{Qiyue Tang}{Obstructions to categorifying cluster algebras}
\vspace{-1.6em}
{\small\tableofcontents}
\vspace{-.9em}

\section{Introduction}\label{sec:intro}

\subsection{The existence question}
A mutation replaces one variable $x$ of a cluster by a variable $x^*$.
The product $xx^*$ is a sum of two monomials in the common variables. The categorical interpretation of this identity involves two extensions with the same end terms in opposite orders. For instance, in a triangulated category the exchange triangles have the form
\[
 X\longrightarrow L\longrightarrow X^*\longrightarrow X[1],
 \qquad X^*\longrightarrow N\longrightarrow X\longrightarrow X^*[1].
\]
The summands of $L$ and $N$ record the factors of the two monomials.
We ask whether all mutations of a given cluster algebra can be realized in this way in one category.

Fomin and Zelevinsky introduced cluster algebras in \cite{FZ}. For a hereditary algebra, Buan, Marsh, Reineke, Reiten and Todorov \cite{BMRRT} introduced the cluster category and studied the two complements of an almost complete tilting object. In simply laced Dynkin type the replacement of one complement by the other realizes cluster mutation. Caldero and Chapoton \cite{CC} expressed cluster variables in this case in terms of Euler characteristics of quiver Grassmannians. For acyclic quivers, Caldero and Keller \cite{CK} established the correspondence between clusters and tilting objects and proved the exchange formula.

Buan, Iyama, Reiten and Scott \cite[\S II.1]{BIRS} formulated the two approximation sequences of a weak cluster structure. Their formulation also treats exact categories with a $2$-Calabi--Yau stable category. Palu \cite{Palu} defined a cluster character on a $2$-Calabi--Yau triangulated category with a cluster-tilting object. Its multiplication formula for a pair with one-dimensional first extension space reads
\begin{equation}\label{eq:char}
 \chi(X)\chi(X^*)=\chi(L)+\chi(N).
\end{equation}
Plamondon \cite{Pla} constructed cluster characters on a subcategory of a cluster category in which morphism spaces can be infinite-dimensional.

For a skew-symmetrizable matrix the two entries associated with an edge may have different absolute values. One approach uses the two dimensions of a bimodule of irreducible morphisms over the residue division rings of its endpoints \cite{Ngu}. Another uses a group action. Demonet \cite{Dem} constructed equivariant mutations of maximal rigid objects in stably $2$-Calabi--Yau exact categories. Wu \cite{Wu} used orbit mutations in Higgs categories. In an orbit mutation several indecomposable objects can be replaced simultaneously.

Buan, Marsh and Vatne \cite{BMV} related maximal rigid objects in a cluster tube to the cluster combinatorics of type $B$. The dual types $B$ and $C$ have the same cluster complex. Fu, Geng and Liu \cite[\S 2.3]{FGL} studied type $C$ using exchange triangles in a cluster tube. They expressed a column of the exchange matrix as the difference of the multiplicities in two middle terms. In the May 2018 version of their paper \cite[\S 1.1, v3]{FGL} they asked how to construct a suitable additive categorification for a general skew-symmetrizable cluster algebra.

We study the version of this question given by the exchange formula, as in \cite[\S 4]{HDR}. Each mutable variable is represented by one indecomposable summand. Mutation replaces this summand and preserves the others. The middle terms belong to the additive closure of the common summands. A character takes direct sums to products and satisfies \eqref{eq:char}. Thus the exchange monomials determine the two mutable parts separately. The difference of the two multiplicity vectors alone would allow common summands. We allow a separate choice of category for each input and allow the objects representing a seed to depend on the path of mutations.

\subsection{The counterexamples}
Let $m\ge2$ be an integer. We define a matrix $B_m$ on $2m+6$ vertices. Give weight $m$ to $P,Q,W,Z_1,\ldots,Z_m$ and weight $1$ to $C,A,V,U_1,\ldots,U_m$. The arrows are those in the following paths, with the common arrow $P\to A$ counted once.
\begin{equation}\label{eq:paths}
\begin{array}{lll}
 P\to A\to Q, & P\to W\to Q, & Q\to Z_i\to P,\\
 C\to P\to A, & C\to V\to A, & A\to U_i\to C
\end{array}
 \qquad(1\le i\le m).
\end{equation}
For an arrow $x\to y$ set
\begin{equation}\label{eq:weights}
 b_{xy}=\frac{d_y}{\gcd(d_x,d_y)},\qquad
 b_{yx}=-\frac{d_x}{\gcd(d_x,d_y)},
\end{equation}
where $d_x$ denotes the weight of $x$. All other entries are zero. Since $d_xb_{xy}=-d_yb_{yx}$, the matrix $\diag(d_x)B_m$ is skew-symmetric. Write $\A(B_m)$ for the corresponding coefficient-free cluster algebra.

\begin{main}\label{th:ten}
The rank ten cluster algebra $\A(B_2)$ admits no additive categorification by exchange pairs. In fact, the closed ball of radius four about the initial vertex of its mutation tree admits no additive realization in the sense of Definition~\ref{def:real}.
\end{main}

\begin{main}\label{th:square}
Suppose the exchange matrix at a vertex $t$ of a mutation tree contains $B_m$ as a principal submatrix. If the closed ball of radius $m+2$ about $t$ admits an additive realization, then $m$ is a perfect square.
\end{main}

These theorems use only approximation and exactness properties of the two exchange sequences. The endomorphism rings may be noncommutative and the morphism groups need not be finite-dimensional over a field.

\begin{cor}\label{cor:tri}
For each nonsquare $m\ge2$, $\A(B_m)$ admits no categorification by exchange triangles in a triangulated category.
\end{cor}
\begin{cor}\label{cor:frob}
For each nonsquare $m\ge2$, $\A(B_m)$ admits no categorification by two exchange conflations in an exact category, in particular in a Frobenius exact category.
\end{cor}
\begin{cor}\label{cor:ext}
For each nonsquare $m\ge2$, $\A(B_m)$ admits no categorification by exchange pairs in an extriangulated category.
\end{cor}

The rigid objects and characters in these statements are defined in Section~\ref{sec:data}, where the three corollaries are proved together. Proposition~\ref{prop:packages} extends the square condition to decomposable objects when the middle terms are prescribed as sums of whole retained objects.

\begin{cor}\label{cor:all}
For every $n\ge10$ there is a connected skew-symmetrizable exchange matrix of size $n$ whose coefficient-free cluster algebra admits no additive categorification by exchange pairs.
\end{cor}
\begin{proof}
Attach to $V$ in $B_2$ a directed path with $n-10$ new vertices of weight one. Each new edge has entries $1,-1$ by \eqref{eq:weights}. The resulting matrix is connected and contains $B_2$. Apply Theorem~\ref{th:square} with $m=2$.
\end{proof}

\subsection{Two earlier obstructions}
Let $D_6$ be the last matrix in Demonet's study of group species with potentials \cite[\S 12]{GSP}. For $m=2$ the first row of \eqref{eq:paths} in the order $(P,Q,Z_1,Z_2,W,A)$ gives $D_6^{\mathsf T}$, and the second in the order $(C,A,U_1,U_2,V,P)$ gives $-D_6$. Demonet used the mutations at $(3,5)$, $(4,5)$ and $(3,4,6)$ to compare tensor products of arrow bimodules. He proved that $D_6$ admits no nondegenerate locally free group species with potential over $\mathbb C$. Other approaches use species with pairwise coprime vertex weights \cite{LZ} or modulations over ramified fields subject to sign coherence of the signed multiplicities of simple arrow bimodules under mutation \cite{Fei}. Example~3.13 of \cite{Fei} gives a four-vertex obstruction for the latter type of modulation.

Fomin, Igusa and Lee \cite[Definition~6.1 and Theorem~6.2]{FIL} gave examples of quivers which admit no Hom-finite additive categorification. They kept two vertices fixed and made the number of arrows between them arbitrarily large by mutations at other vertices. This number is bounded by the dimension of the space of morphisms between the two fixed objects in a Hom-finite categorification.

We use the quotient of the morphism space in \cite[Definition~6.1(b)]{FIL} as a bimodule over two quotient endomorphism rings. Composition along the paths in each row of \eqref{eq:paths} gives two descriptions of a fixed bimodule. The common arrow $P\to A$ then gives a ring extension $S\subset R$ and a left $S$-basis $c_1,\ldots,c_m$ of $R$ such that
\[
 R\otimes_S R\iso R^{\oplus m}\quad\text{as $R$-bimodules},
 \qquad R=\bigoplus_{i=1}^m S c_i,\qquad c_1=1,\quad c_i s=s c_i\ (s\in S).
\]
For $m=2$, the element $c_2$ is central in $R$. The first isomorphism gives $c_2\otimes1=1\otimes c_2$, contrary to the second equality. For arbitrary $m$ we pass to the centralizer of $S$ in $R$.

\subsection{Extriangulated cluster structures}
Nakaoka and Palu \cite{NP} introduced extriangulated categories, in which exact and triangulated categories have a common extension calculus. Partial stabilisation of a Frobenius exact category provides examples in which some projective-injective objects are retained as coefficients \cite{Pre}. Grabowski and Pressland \cite{GP} developed cluster structures and characters in this setting. Their stable category is Hom-finite, although the original category can have infinite-dimensional morphism spaces.

Consider the skew-symmetric matrix
\begin{equation}\label{eq:three}
 B_{\rm cyc}=\begin{pmatrix}0&4&-4\\-4&0&4\\4&-4&0\end{pmatrix}.
\end{equation}
Here $x_1x_1'=x_2^4+x_3^4$, and the other exchanges are obtained by cyclic permutation.
\begin{main}\label{th:growth}
No cluster structure in the sense of Grabowski and Pressland \cite[Definitions 2.16 and 2.56]{GP} has a reachable exchange matrix containing $B_{\rm cyc}$ as a principal submatrix.
\end{main}

Chang and Tang \cite[Corollary 4.6 and \S 5.1]{CT} obtained a numerical obstruction to Jacobi-finiteness and applied it to this three-cycle. In Section~\ref{sec:growth} we derive a growth inequality directly from the six exchange conflations at a single seed. The inequality allows common summands in the two middle terms. The contradiction uses only the dimensions of morphism spaces modulo maps through the remaining objects.

\subsection{Quantum cluster algebras}
Berenstein and Zelevinsky \cite{BZ} introduced quantum cluster algebras. For acyclic seeds Qin \cite{Qin} expressed quantum cluster variables in terms of Serre polynomials, and Rupel \cite{Rup} constructed quantum cluster characters for valued quivers over finite fields. The coefficients in the latter formula count subobjects with a power of the quantum parameter depending on their dimension vector. After Conjecture~1.3 in \cite{Rup}, Rupel suggested looking for a category in which his formula would give all quantum cluster variables and monomials. Chen, Xiao and Xu \cite[Definitions 4.7 and 4.11]{CXX} studied weighted quantum cluster functions and multiplication formulas.

We consider two questions. In the first, each exchange is realized by two sequences, with powers of the quantum parameter allowed in the multiplication formula. We call this a strong quantum additive categorification (Section~\ref{sec:quantum}).
\begin{cor}\label{cor:strong}
For every nonsquare $m\ge2$, the quantum seed with principal coefficients and principal part $B_m$ admits no strong quantum additive categorification. For $m=2$ the obstruction occurs within radius four.
\end{cor}

In the second question we ask only for a formula for the individual variables in the initial quantum torus. We call the positive submodule formula \eqref{eq:weak} a weak realization. Corollary~\ref{cor:weak} answers this question using the following result.

\begin{main}\label{th:width}
For the coefficient-free seed of rank six in \eqref{eq:G}, no fixed finite-dimensional algebra and single linear map realize the Newton polytopes of all noninitial cluster variables as images of submodule polytopes up to individual translations. This holds both for indeterminate $v$ and for every real $v>0$.
\end{main}

A submodule polytope is the convex hull of the composition multiplicity vectors of the submodules of a module. The obstruction in Theorem~\ref{th:width} concerns a sequence of variables. The next result concerns one variable and allows a length category without projective covers.

\begin{main}\label{th:count}
There is a quantum seed of rank seven with principal coefficients and a cluster variable $Z$ such that, for every prime power $q$, the specialization of $Z$ at $v=\sqrt q$ admits no subobject formula \eqref{eq:weighted} in any Hom-finite $\mathbb F_q$-linear abelian length category.
\end{main}

Corollary~\ref{cor:joint} gives a single connected coefficient-free seed exhibiting the obstructions of Theorems~\ref{th:square}, \ref{th:growth} and~\ref{th:width}. Theorem~\ref{th:count} allows an arbitrary integral power of $v$ for each composition vector. The calculation of the required coefficients is included in Section~\ref{sec:count}.

\section{Exchange data}\label{sec:data}

\subsection{Matrix mutation}
Let $n\ge2$ and let $B=(b_{ij})$ be an integral $n\times n$ matrix such that $DB$ is skew-symmetric for some $D=\diag(d_1,\ldots,d_n)$ with positive integral entries on the diagonal. Put $[r]_+=\max\{r,0\}$. We use the column convention of \cite{FZ}. A seed consists of $B$ and an $n$-tuple $\mathbf x=(x_1,\ldots,x_n)$ of algebraically independent generators of the ambient field $\mathcal F$ over $\QQ$. Mutation in direction $k$ replaces $B$ by $B'=(b'_{ij})$ and $x_k$ by $x'_k$, where
\begin{align}
 b'_{ij}&=\begin{cases}
 -b_{ij} &\text{if } i=k\text{ or }j=k,\\
 b_{ij}+[b_{ik}]_+[b_{kj}]_+-[-b_{ik}]_+[-b_{kj}]_+ &\text{otherwise},
 \end{cases}\label{eq:mut}\\
 x_kx'_k&=\prod_{i\ne k} x_i^{[b_{ik}]_+}
               +\prod_{i\ne k} x_i^{[-b_{ik}]_+}.\label{eq:exchange}
\end{align}
The other variables stay fixed. To see that $DB'$ is skew-symmetric, take $i,j\ne k$. We have $d_j[b_{jk}]_+=d_k[-b_{kj}]_+$ and $d_k[b_{ki}]_+=d_i[-b_{ik}]_+$. Thus
\[
 d_j[b_{jk}]_+[b_{ki}]_+=d_i[-b_{ik}]_+[-b_{kj}]_+ .
\]
Reversing all signs gives the other product, so $d_i(b'_{ij}-b_{ij})=-d_j(b'_{ji}-b_{ji})$. For the $k$th row and column the assertion follows from sign reversal.

A second mutation in direction $k$ interchanges the two monomials and subtracts the increment in \eqref{eq:mut}. Hence mutation is involutive. In particular each new cluster still generates the same field and its $n$ elements are algebraically independent.

Let $\T_n$ be the $n$-regular tree with edges labelled $1,\ldots,n$, each label occurring once at each vertex. An initial seed determines a seed at every vertex by mutation along the unique path from the initial vertex. The $\ZZ$-subalgebra generated by all cluster variables is $\A(B)$. Distance on $\T_n$ counts edges. A ball carries all edges having both ends in the ball.

\subsection{Additive realizations}
For a family $J$ of objects in an additive category $\C$ write $\add J$ for the full subcategory of summands of finite direct sums of its members. Write $Y^r$ for the sum of $r$ copies of $Y$, with $Y^0=0$. A map $X\to L$ with $L\in\add J$ is a left $\add J$-approximation if every map $X\to Y$ with $Y\in\add J$ factors through it. A right approximation is defined dually.

\begin{defn}\label{def:real}
An \emph{additive realization} on a subtree of $\T_n$ consists of the following data in one additive category $\C$.

\smallskip
\noindent\textup{(i)} At each vertex there are objects $T_1,\ldots,T_n$ and a family of fixed objects common to the subtree. All objects listed at a vertex are pairwise nonisomorphic and have nonzero local endomorphism rings.

\smallskip
\noindent\textup{(ii)} Along an edge labelled $k$, $X=T_k$ is replaced by $X^*$ and each other object is retained. Write $U$ for the retained family. There are two pairs of maps
\begin{equation}\label{eq:pairs}
 X\xrightarrow{f}L_X\xrightarrow{g}X^*,
 \qquad X^*\xrightarrow{f'}N_X\xrightarrow{g'}X .
\end{equation}
Each middle term is a finite sum of objects of $U$. On deleting the fixed objects from these sums, their unordered pair, counted with multiplicity, is
\begin{equation}\label{eq:terms}
 \left\{\bigoplus_{i\ne k}T_i^{[b_{ik}]_+},\
         \bigoplus_{i\ne k}T_i^{[-b_{ik}]_+}\right\}.
\end{equation}
Here $B$ is the matrix before mutation. Reading the edge backwards interchanges the two pairs and negates column $k$.

\smallskip
\noindent\textup{(iii)} The first maps are left $\add U$-approximations and the second maps are right $\add U$-approximations. Applying either $\Hom(Y,-)$ or $\Hom(-,Y)$ to either pair gives a sequence exact at the middle for every object $Y$ of $\C$.
\end{defn}

A Krull--Schmidt category is an additive category in which each object has a finite decomposition into objects with nonzero local endomorphism rings, unique up to isomorphism and order. In such a category we can replace the multiplicity requirement \eqref{eq:terms} by a character condition. On the isomorphism classes of finite sums of the objects occurring on the tree take a function $\chi$ with values in $\mathcal F$ satisfying
\[
 \chi(0)=1,\qquad \chi(Y\oplus Z)=\chi(Y)\chi(Z),\qquad \chi(T_i)=x_i
\]
at each seed. It takes the value $1$ on fixed objects and satisfies \eqref{eq:char} at each edge with $L=L_X$, $N=N_X$. We call data \textup{(i)}--\textup{(iii)} on the whole tree with this replacement an \emph{additive categorification by exchange pairs}.

\begin{lemma}\label{lem:char}
Such a character forces \eqref{eq:terms}.
\end{lemma}
\begin{proof}
Write the mutable parts of $L_X,N_X$ as $\bigoplus_{i\ne k}T_i^{a_i}$ and $\bigoplus_{i\ne k}T_i^{c_i}$. The value of $\chi(X^*)$ is $x'_k$. Equations \eqref{eq:char} and \eqref{eq:exchange} give
\[
 \prod_{i\ne k}x_i^{a_i}+\prod_{i\ne k}x_i^{c_i}
  =\prod_{i\ne k}x_i^{[b_{ik}]_+}+\prod_{i\ne k}x_i^{[-b_{ik}]_+}.
\]
The distinct monomials in these variables are linearly independent over $\QQ$. Comparing coefficients gives equality of the two multisets of exponent vectors, also when the column is zero. The assertion follows by the direct sum decompositions.
\end{proof}

With geometric coefficients each monomial on the right of \eqref{eq:exchange} is multiplied by a monomial in additional independent frozen variables. Suppose the characters of the fixed objects are monomials in the frozen variables with coefficient one. Specializing the frozen variables to $1$ in the two exchange polynomials at the given seed gives the same comparison of mutable exponents.

\subsection{Exchange conflations}
We recall the extension properties needed below. In an extriangulated category in the sense of Nakaoka and Palu \cite[Definition 2.12]{NP}, $\E:\C^{\op}\times\C\to\mathrm{Ab}$ is biadditive. A class $\delta\in\E(C,A)$ is realized by an extriangle
$A\xrightarrow{x}B\xrightarrow{y}C$, also called a conflation when the class is understood. Realizations are taken up to isomorphism of the middle term fixing the ends. The zero class has the split realization $A\to A\oplus C\to C$. Given a second such realization with primes, a morphism of extensions is a pair $a:A\to A'$, $c:C\to C'$ satisfying $a_*\delta=c^*\delta'$, where the two operations are induced by functoriality. By (ET2) it admits a middle map making both squares commute. By (ET3) a commutative first square extends to a morphism of extriangles, and dually for the last square. We use these axioms and additivity of realizations.

A family is rigid if $\E(Y,Z)=0$ for any two of its members, allowing $Y=Z$. In an \emph{extriangulated categorification by exchange pairs} we replace condition \textup{(iii)} by rigidity at each vertex and the requirement that both pairs in \eqref{eq:pairs} be extriangles. We retain the character condition. In a triangulated category we take $\E(C,A)=\Hom(C,A[1])$ and use distinguished triangles, omitting the connecting maps. In an exact category we take classes of extensions and use short exact sequences in the given exact structure. A Frobenius category has enough projectives and enough injectives, with the two classes equal. Here projectives lift along the second maps of conflations (deflations), and injectives extend along the first maps (inflations). Having enough of them means that every object receives such a deflation from a projective and admits such an inflation into an injective.

\begin{lemma}\label{lem:maps}
Rigidity at the two adjacent seeds and the two exchange conflations imply condition \textup{(iii)} of Definition~\ref{def:real}.
\end{lemma}
\begin{proof}
For the extriangle realizing $\delta$, apply (ET3) from $A\xrightarrow{1}A\to0$ with first square $(1_A,x)$. This gives $yx=0$. For $b:B\to Y$ with $bx=0$, apply (ET3) to the square $(0,b)$ into $0\to Y\xrightarrow{1}Y$. We obtain $b=cy$ for some $c:C\to Y$. Dually a map $b:Y\to B$ with $yb=0$ factors through $x$ by the last square from $Y\xrightarrow{1}Y\to0$.

If $a:A\to Y$ satisfies $a_*\delta=0$, the endpoint maps $(a,0)$ to $Y\xrightarrow{1}Y\to0$ give by (ET2) a map $b:B\to Y$ with $bx=a$. Dually $c:Y\to C$ with $c^*\delta=0$ lifts through $y$. For $Y\in\add U$ apply these statements as follows.
\[
\begin{array}{c|cccc}
 \text{map}&X\to Y&Y\to X^*&X^*\to Y&Y\to X\\
 \text{factor through}&f&g&f'&g'\\
 \text{obstruction group}&\E(X^*,Y)&\E(Y,X)&\E(X,Y)&\E(Y,X^*)
\end{array}
\]
All four groups vanish by the two rigidities and biadditivity.
\end{proof}

\begin{proof}[Proof of Corollaries~\ref{cor:tri}--\ref{cor:ext}]
Lemmas~\ref{lem:char} and~\ref{lem:maps} give an additive realization. Theorem~\ref{th:square} applied at the initial vertex forces $m$ to be a square.
\end{proof}

\section{The matrices and their mutations}\label{sec:matrix}

In the order $P,A,Q,C,Z_1,Z_2,W,U_1,U_2,V$ the ten-vertex matrix is
\begin{equation}\label{eq:B2}
 B_2=\left(\begin{array}{rrrrrrrrrr}
0&1&0&-1&-1&-1&1&0&0&0\\
-2&0&2&0&0&0&0&1&1&-1\\
0&-1&0&0&1&1&-1&0&0&0\\
2&0&0&0&0&0&0&-1&-1&1\\
1&0&-1&0&0&0&0&0&0&0\\
1&0&-1&0&0&0&0&0&0&0\\
-1&0&1&0&0&0&0&0&0&0\\
0&-1&0&1&0&0&0&0&0&0\\
0&-1&0&1&0&0&0&0&0&0\\
0&1&0&-1&0&0&0&0&0&0
 \end{array}\right).
\end{equation}
The symmetrizer is $\diag(2,1,2,1,2,2,2,1,1,1)$. For instance, $P\to A$ gives $(b_{PA},b_{AP})=(1,-2)$, whereas $A\to Q$ gives $(b_{AQ},b_{QA})=(2,-1)$. The first two columns yield
\begin{align*}
 x_Px'_P&=x_C^2x_{Z_1}x_{Z_2}+x_A^2x_W,\\
 x_Ax'_A&=x_Px_V+x_Qx_{U_1}x_{U_2}.
\end{align*}
Writing each vertex also for its current summand, we obtain the following pairs of mutable parts of the middle terms
\[
 \{C^2\oplus Z_1\oplus Z_2,\ A^2\oplus W\},
 \qquad
 \{P\oplus V,\ Q\oplus U_1\oplus U_2\}.
\]

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.80cm,>=Stealth,
 every node/.style={font=\small,circle,draw,inner sep=1pt,minimum size=7.6mm},
 high/.style={draw=blue!75!black,fill=blue!4,text=blue!75!black},
 low/.style={draw=red!78!black,fill=red!4,text=red!78!black}]
\node[high](P) at (0,0) {$P$}; \node[low](A) at (0,-2) {$A$};
\node[high](Q) at (5.7,0) {$Q$}; \node[low](C) at (-5.7,-2) {$C$};
\node[high](W) at (2.85,0) {$W$}; \node[low](V) at (-2.85,-2) {$V$};
\node[high](Z1) at (2.85,1.36) {$Z_1$}; \node[high](Z2) at (2.85,2.82) {$Z_2$};
\node[low](U1) at (-2.85,-3.36) {$U_1$}; \node[low](U2) at (-2.85,-4.82) {$U_2$};
\foreach \i/\j in {P/W,W/Q,Q/Z1,Z1/P,Q/Z2,Z2/P,C/V,V/A,A/U1,U1/C,A/U2,U2/C,A/Q,C/P}
 \draw[->,semithick] (\i)--(\j);
\draw[->,very thick] (P)--(A);
\end{tikzpicture}
\caption{The two rows of \eqref{eq:paths} for $m=2$. Blue vertices have weight two and red vertices have weight one. The rows share the arrow $P\to A$.}
\label{fig:ten}
\end{figure}

For general $m$ use the following notation for either row of \eqref{eq:paths}.
\begin{equation}\label{eq:rows}
\begin{array}{c|ccccc|cc}
 &p&q&a&w&z_i&b_{pa}&b_{aq}\\ \hline
 \text{first row}&P&Q&A&W&Z_i&1&m\\
 \text{second row}&C&A&P&V&U_i&m&1
\end{array}
\end{equation}
Thus $p,q$ are the endpoints. The intermediate vertices are $a,w,z_1,\ldots,z_m$. The forward paths go from $p$ to $q$ via $a,w$, and the reverse paths go from $q$ to $p$ via the $z_i$. Each sequence starts at the same seed containing the chosen row. Mutation at an index of a principal submatrix commutes with restriction to that submatrix by \eqref{eq:mut}.

\begin{lemma}\label{lem:mut}
For each of the sequences
\begin{equation}\label{eq:seq}
 (a,z_1,\ldots,z_m),\qquad (w,z_i)\quad(1\le i\le m)
\end{equation}
the final entry $b_{pq}$ is zero. Within the row exactly the paths through the chosen intermediate vertices are reversed.
\end{lemma}
\begin{proof}
Two different intermediate vertices have zero entries between them. When one is mutated, \eqref{eq:mut} leaves the entire row and column of the other unchanged. Induction shows that this remains true at every step. Thus the only possible change within the row apart from reversals of incident arrows is between $p$ and $q$.

At $a$ the increment of $b_{pq}$ is $1\cdot m$ or $m\cdot1$ by \eqref{eq:rows}. At $w$ it is $1\cdot1$. At $z_i$ both $b_{pz_i}$ and $b_{z_iq}$ equal $-1$, so the increment is $-1$. Starting at zero, we obtain $m-m=0$ or $1-1=0$. The entry $b_{qp}$ has the opposite increments since $d_p=d_q$.
\end{proof}

For \eqref{eq:B2} the six sequences, read from left to right, give
\begin{equation}\label{eq:six}
\begin{array}{ccc@{\qquad}ccc}
\toprule
 \text{entry}&\text{sequence}&\text{values}&
 \text{entry}&\text{sequence}&\text{values}\\ \midrule
 b_{PQ}&(A,Z_1,Z_2)&0,2,1,0& b_{CA}&(P,U_1,U_2)&0,2,1,0\\
 b_{PQ}&(W,Z_1)&0,1,0& b_{CA}&(V,U_1)&0,1,0\\
 b_{PQ}&(W,Z_2)&0,1,0& b_{CA}&(V,U_2)&0,1,0\\ \bottomrule
\end{array}
\end{equation}
Each sequence in \eqref{eq:seq} has length at most $m+1$. At every vertex on it, including the last one, the edge in each direction lies in the ball of radius $m+2$. We may therefore use all exchange maps at these vertices.

\section{The bimodule of an arrow}\label{sec:arrow}

Fix a vertex where exchanges in all directions are available. Let $T$ be the set of all current summands, including the fixed ones. For a collection $J$ of objects denote by $[J](X,Y)$ the subgroup of maps from $X$ to $Y$ factoring through an object of $\add J$. A finite sum of such maps factors through the direct sum of the intermediate objects. A factorization through a direct summand extends to the whole sum by its split inclusion and projection. These subgroups form an ideal, denoted by $[J]$. Inside brackets we take the union of the listed collections, treating each object as a singleton. We omit the arguments of an ideal when they are clear. Composition is written from right to left.

\begin{lemma}\label{lem:lift}
In \eqref{eq:pairs} let $J\subseteq U$ and $Y\in\add U$. If $N_X\in\add J$, precomposition with $f$ induces an isomorphism of abelian groups
\[
 \Hom(L_X,Y)/[J]\longrightarrow\Hom(X,Y)/[J].
\]
If $L_X\in\add J$, postcomposition with $g'$ induces an isomorphism
\[
 \Hom(Y,N_X)/[J]\longrightarrow\Hom(Y,X)/[J].
\]
\end{lemma}
\begin{proof}
The maps are well defined since $[J]$ is an ideal. Both are surjective by the approximation property. Suppose $hf=ba$ with $a:X\to J_0$ and $J_0\in\add J$. Write $a=a'f$ by left approximation. Then $(h-ba')f=0$, so middle exactness gives $h-ba'=cg$ for some $c:X^*\to Y$. Write $c=c'f'$ by the other left approximation. Hence $h=ba'+c'f'g$ factors through $J_0\oplus N_X$.

For the second map suppose $g'h=ba$ with $b:J_0\to X$ and $J_0\in\add J$. Write $b=g'b'$. From $g'(h-b'a)=0$ we obtain $h-b'a=f'c$ for some $c:Y\to X^*$. Now $c=gc'$ by right approximation, so $h=b'a+f'gc'$ factors through $J_0\oplus L_X$.
\end{proof}

For distinct mutable summands $X,Y$ put
\begin{equation}\label{eq:RM}
 R_X=\End(X)/[T\setminus\{X\}],\qquad
 M_{YX}=\Hom(X,Y)/[T\setminus\{X,Y\}].
\end{equation}
All rings have an identity. We use the same symbol for a morphism and its class in an additive quotient. For a local ring the nonunits form a two-sided ideal, its Jacobson radical. In particular its only idempotents are $0,1$, since for an idempotent $e$ one of $e$ and $1-e$ is a unit. If a composite $X\to Y\to X$ were a unit, we could write $ri=1_X$ for maps $i:X\to Y$, $r:Y\to X$. Then $ir$ would be a nonzero idempotent of $\End(Y)$ and hence the identity. This contradicts $X\not\iso Y$. Consequently $[T\setminus\{X\}](X,X)$ is contained in $\rad\End(X)$, and $R_X$ is nonzero and local. The same argument applies to every listed summand.

\begin{lemma}\label{lem:arrow}
For distinct mutable summands $X,Y$, the following conditions are equivalent.
\[
 M_{YX}\ne0,\qquad Y\text{ occurs in }L_X,\qquad X\text{ occurs in }N_Y .
\]
In this case $M_{YX}$ is an $(R_Y,R_X)$-bimodule. It is free on the left and on the right. Its left basis consists of the components $X\to Y$ of $f$ in the exchange at $X$, and its right basis consists of the components $X\to Y$ of $g'$ in the exchange at $Y$.
\end{lemma}
\begin{proof}
Set $J=T\setminus\{X,Y\}$. If $Y$ is absent from $L_X$, every map $X\to Y$ factors through $\add J$ by left approximation. If $X$ is absent from $N_Y$, right approximation at $Y$ gives the same conclusion.

Suppose $Y$ occurs $r>0$ times in $L_X$. By \eqref{eq:terms} it is absent from $N_X$. Hence every $Y\to X$ factors through $N_X\in\add J$. A map $X\to X$ through $Y$ or a map $Y\to Y$ through $X$ therefore factors through $\add J$. This proves
\[
 \End(X)/[J]=R_X,\qquad \End(Y)/[J]=R_Y .
\]
The actions by composition descend to these rings. If $f_1,\ldots,f_r$ are the components in question, Lemma~\ref{lem:lift} gives
\[
 R_Y^r\longrightarrow M_{YX},\qquad
 (a_1,\ldots,a_r)\longmapsto\sum_{j=1}^r a_j f_j
\]
as an isomorphism of left $R_Y$-modules, since all remaining summands of $L_X$ belong to $J$. In particular $M_{YX}\ne0$.

If $X$ occurs $s>0$ times in $N_Y$, then $L_Y\in\add J$ and every $Y\to X$ factors through $L_Y$. The second isomorphism of Lemma~\ref{lem:lift} at $Y$ gives the right module isomorphism $(a_j)_{j=1}^s\mapsto\sum_j g'_j a_j$ from $R_X^s$ to $M_{YX}$. This proves all the assertions.
\end{proof}

Draw the matrix arrow $X\to Y$ when $b_{XY}>0$. At any nonisolated vertex $X$ the mutable part of $L_X$ is given either by the negative part of its column or by the positive part. For $b_{XY}>0$ we have $b_{YX}<0$. Thus $Y$ occurs in $L_X$ precisely when $X$ uses the negative part, and $X$ occurs in $N_Y$ precisely when $Y$ uses the negative part. By Lemma~\ref{lem:arrow} these choices agree along every edge. On each connected component the arrows given by $M_{YX}\ne0$ therefore agree with the matrix arrows or are all reversed.

Passing to the opposite category interchanges the two middle terms and reverses the arrows. We can consequently assume agreement on the connected configuration \eqref{eq:paths} at the initial vertex of our comparisons. The same choice is available for either row alone. With this orientation, the ranks along $X\to Y$ are
\begin{equation}\label{eq:ranks}
 \text{left $R_Y$-rank of }M_{YX}=-b_{YX},\qquad \text{right $R_X$-rank of }M_{YX}=b_{XY}.
\end{equation}

\section{Composition along two-step paths}\label{sec:comp}

Choose one row of \eqref{eq:paths} and use \eqref{eq:rows}. Let $D_0$ consist of all summands outside this row, including fixed summands. They remain unchanged throughout \eqref{eq:seq}. All factorizations through a collection of objects below mean factorizations through its additive closure.

\begin{lemma}\label{lem:orient}
The arrows given by the bimodules agree with the matrix arrows on the row at each step of \eqref{eq:seq}.
\end{lemma}
\begin{proof}
Take $h=w$ in the first sequence and $h=a$ in each of the other sequences. The path $p\to h\to q$ is unchanged. Initially $\Hom(p,h)/[q,D_0]$ maps onto the nonzero module $M_{hp}$. The objects defining this quotient remain fixed. If the choice of signs on the row were reversed at some step, the right approximation of $h$ would have source in $\add(\{q\}\cup D_0)$, since the only neighbors of $h$ in the row are $p,q$. Every $p\to h$ would then be zero in the fixed quotient. This is impossible. The row stays connected since each intermediate vertex remains adjacent to both endpoints.
\end{proof}

\begin{lemma}\label{lem:replace}
The two replacements of $z_i$ in the sequences $(a,z_1,\ldots,z_m)$ and $(w,z_i)$ are isomorphic.
\end{lemma}
\begin{proof}
Write $z=z_i$ and denote the two pairs starting at $z$ by
\[
 z\xrightarrow{f_j} L_j\xrightarrow{g_j} Y_j,\qquad j=1,2 .
\]
Just before either mutation the path through $z$ is $q\to z\to p$. By Lemma~\ref{lem:orient}, $L_j$ belongs to $\add(\{p\}\cup D_0)$ and contains $p$. Each $f_j$ is a left approximation by this same subcategory. Choose $s:L_1\to L_2$ and $t:L_2\to L_1$ with $sf_1=f_2$ and $tf_2=f_1$. As $g_2sf_1=0$, $g_1tf_2=0$ and $(ts-1)f_1=0$, middle exactness gives maps $u:Y_1\to Y_2$, $v:Y_2\to Y_1$ and $b:Y_1\to L_1$ with
\[
 g_2s=ug_1,\qquad g_1t=vg_2,\qquad ts-1=bg_1 .
\]
The test objects in this argument may belong to different branches of the tree. If $g_j=0$, middle exactness applied to $\Hom(L_j,-)$ gives $1_{L_j}=f_jr$ for some $r:L_j\to z$. Then $p$ is a retract of $z$, contradicting the local endomorphism ring argument after \eqref{eq:RM}. Thus $g_j\ne0$.

Now $vug_1=g_1ts=(1+g_1b)g_1$. The endomorphism $vu-1-g_1b$ is a nonunit since it kills $g_1\ne0$. Also $g_1b$ belongs to $\rad\End(Y_1)$ since it factors through retained summands. Hence $vu-1\in\rad\End(Y_1)$ and $vu$ is a unit. Interchanging the indices gives that $uv$ is a unit as well. Thus $u$ has both a left and a right inverse and is an isomorphism.
\end{proof}

\subsection{The endpoint rings}
Consider the beginning or the end of one sequence in \eqref{eq:seq}. There is no edge between $p$ and $q$. For the moment put any subset of the intermediate vertices into the background together with $D_0$ and denote the resulting set by $D'$. In the additive quotient $\HH=\C/[D']$ the morphism group $\HH(X,Y)$ is $\Hom_{\C}(X,Y)/[D'](X,Y)$. In formulas involving $\HH$, brackets denote the images of the corresponding ideals. Group the remaining intermediate vertices into the two sets
\[
 F=\{v:p\to v\to q\},\qquad G=\{u:q\to u\to p\}.
\]
A replaced vertex denotes its new object. For $v\in F$ and any other summand of the current cluster, maps to $v$ factor through $p$ in $\HH$ and maps from $v$ factor through $q$. Indeed, in the right approximation of $v$ only copies of $p$ survive, and in the left approximation only copies of $q$ survive. For $u\in G$ the two endpoints are interchanged.

\begin{lemma}\label{lem:stable}
For $v\in F$ we have
\begin{align}
 R_p&=\HH(p,p)/[q],&R_q&=\HH(q,q)/[p],&
 R_v&=\HH(v,v)/[p,q],\label{eq:stable}\\
 M_{vp}&=\HH(p,v)/[q],& M_{qv}&=\HH(v,q)/[p].&&\label{eq:stable2}
\end{align}
\end{lemma}
\begin{proof}
It suffices to remove the other intermediate vertices from the ideals in \eqref{eq:RM}. A composite $p\to h\to p$ through an intermediate vertex factors through $q$ by its second map if $h\in F$ and by its first map if $h\in G$. Similarly $q\to h\to q$ factors through $p$ by its first map for $h\in F$ and by its second for $h\in G$. A composite $v\to h\to v$ with $h\ne v$ factors through $q$ by its first map.

For $p\to h\to v$ with $h\ne v$, the second map factors through $q$ if $h\in F$, and the first does so if $h\in G$. For $v\to h\to q$ with $h\ne v$, the first map factors through $p$ if $h\in F$, and the second does so if $h\in G$. This proves both formulas.
\end{proof}

\subsection{The composition map}
Now take $D'$ to be $D_0$ together with all unchosen intermediate vertices of the sequence. Thus $D'$ is fixed throughout that sequence, whereas $F,G$ are computed separately at its two ends. Put
\[
 H=\HH(p,q),\qquad K=\HH(q,p).
\]
Products of morphism groups denote sums of composites. Thus $HKH$ is the subgroup of $H$ generated by the $h_2kh_1$ with $h_1,h_2\in H$ and $k\in K$.

\begin{prop}\label{prop:comp}
Composition induces an isomorphism of $(R_q,R_p)$-bimodules
\begin{equation}\label{eq:comp}
 \bigoplus_{v\in F} M_{qv}\ox_{R_v} M_{vp}
       \longrightarrow H/HKH,\qquad y\ox x\longmapsto yx+HKH .
\end{equation}
The target and its two ring actions are the same at the beginning and the end of the sequence.
\end{prop}
\begin{proof}
First we compute two factorization ideals in $\HH$. Since the left approximation of $q$ has only summands from $G$ after passing to $\HH$, every map $q\to p$ factors through $G$. Thus $HKH\subseteq[G](p,q)$. For $u\in G$, every map $p\to u$ factors through $q$ and every map $u\to q$ through $p$. A composite $p\to u\to q$ is therefore a sum of composites along $p\to q\to p\to q$. Hence
\begin{equation}\label{eq:ideals}
 [G](p,q)=HKH,\qquad [G](v,q)=[p](v,q)\quad(v\in F).
\end{equation}
For the second equality, a map $u\to q$ factors through $p$ for $u\in G$. Conversely, a map $v\to p$ factors through $q$ and every map $q\to p$ factors through $G$.

The subgroup $HKH$ is stable under both endpoint actions. Since $[p](q,q)=HK$ and $[q](p,p)=KH$, we have $[p](q,q)H=HKH=H[q](p,p)$. By \eqref{eq:stable} the left and right actions on the quotient descend to $R_q$ and $R_p$, respectively. Changing the representative of $x$ in \eqref{eq:stable2} adds a map through $q$. The ensuing map $q\to v$ factors through $p$, so the change in $yx$ belongs to $HKH$. Changing $y$ adds a map through $p$, and $v\to p$ factors through $q$, with the same result. Associativity of composition gives balancing over $R_v$ and linearity for the two outer actions.

To prove bijectivity, apply Lemma~\ref{lem:lift} in $\C$ at $X=p$ with $Y=q$ and $J=G\cup D'$. We have $N_p\in\add J$. For any $X,Y$ the quotient by $[J]$ is $\HH(X,Y)/[G]$, since $[J]=[D']+[G]$ in $\C$. Outside $D'$ the summands of $L_p$ are the $v\in F$ with multiplicities $r_v=-b_{vp}$. By \eqref{eq:ideals} and \eqref{eq:stable2} the isomorphism of that lemma reads
\begin{equation}\label{eq:basis}
 \bigoplus_{v\in F} M_{qv}^{r_v}\longrightarrow H/HKH,\qquad
 (y_{vj})\longmapsto\sum_{v\in F}\sum_{j=1}^{r_v} y_{vj} f_{vj}+HKH ,
\end{equation}
where $f_{vj}:p\to v$ are the components of the left approximation. Indeed the $v$-component of the source before taking its copies is $\HH(v,q)/[G]=\HH(v,q)/[p]$. By Lemma~\ref{lem:arrow} the classes of $f_{vj}$ form a left $R_v$-basis of $M_{vp}$. Hence $(y_{vj})_j\mapsto\sum_j y_{vj}\ox f_{vj}$ identifies $M_{qv}^{r_v}$ with the tensor product in \eqref{eq:comp}. Its inverse sends $y\ox\sum_j a_j f_{vj}$ to $(ya_j)_j$. Under these identifications \eqref{eq:basis} is precisely \eqref{eq:comp}.

Finally $p,q,D'$ are unchanged by the sequence. Thus $H,K$ and their composition are fixed, as are the endpoint rings and actions by \eqref{eq:stable}.
\end{proof}

\subsection{Comparison of different sequences}
For a forward path through $v$ write
\[
 X_v=M_{qv}\ox_{R_v}M_{vp}.
\]
We now compare paths occurring in different sequences. Apply Lemma~\ref{lem:stable} with $D'=D_0$. In the original category its formulas become
\begin{align*}
 R_p&=\End(p)/[q,D_0],\qquad R_q=\End(q)/[p,D_0],\\
 R_v&=\End(v)/[p,q,D_0],\\
 M_{vp}&=\Hom(p,v)/[q,D_0],\qquad M_{qv}=\Hom(v,q)/[p,D_0].
\end{align*}
Only $p,q,v,D_0$ occur on the right. By Lemma~\ref{lem:replace} the two occurrences of $z_i^*$ are isomorphic. For an isomorphism $u:v\to v'$ the middle ring is transported by $r\mapsto uru^{-1}$. The formulas above show that
\[
 y\ox x\longmapsto yu^{-1}\ox ux
\]
descends to the tensor products, since $(yr)u^{-1}=(yu^{-1})(uru^{-1})$ and $u(rx)=(uru^{-1})ux$. Its inverse is obtained from $u^{-1}$, and the endpoint actions are unchanged. Replacing $u$ by $ua$ for an automorphism $a$ of $v$ gives the same map since $ya^{-1}\ox ax=y\ox x$ over $R_v$.

In $(a,z_1,\ldots,z_m)$ the chosen forward vertices at the two ends are respectively $a$ and $z_1^*,\ldots,z_m^*$. In $(w,z_i)$ they are $w$ and $z_i^*$. Applying Proposition~\ref{prop:comp} separately to each sequence gives
\[
 X_a\iso\bigoplus_{i=1}^m X_{z_i^*},\qquad X_w\iso X_{z_i^*}\quad(1\le i\le m).
\]
The preceding identifications give $X_a\iso X_w^{\oplus m}$ over the initial endpoint rings. Writing out both rows yields
\begin{align}
 M_{QA}\ox_{R_A}M_{AP}
 &\iso (M_{QW}\ox_{R_W} M_{WP})^{\oplus m},\label{eq:high}\\
 M_{AP}\ox_{R_P}M_{PC}
 &\iso (M_{AV}\ox_{R_V} M_{VC})^{\oplus m}.\label{eq:low}
\end{align}
All bimodules in these two isomorphisms are taken at the initial vertex. In particular the same bimodule $\Hom(P,A)/[T\setminus\{P,A\}]$ occurs in both.

\section{The common arrow and the ten-vertex example}\label{sec:ten}

\begin{lemma}\label{lem:rankone}
Let $M$ be a $(B,D)$-bimodule over local rings, free of rank one on both sides. Every left basis $e$ is a right basis, and $ed=\theta(d)e$ defines a ring isomorphism $\theta:D\to B$.
\end{lemma}
\begin{proof}
Write a right basis as $ue$, with $u\in B$. There exist $d\in D$ and $a\in B$ such that $e=(ue)d$ and $ed=ae$. Hence $ua=1$ and $u$ is a unit since the nonunits form an ideal. Left multiplication by $u^{-1}$ is a right module automorphism, so $e$ is a right basis. Both basis properties give bijectivity of $\theta$. It is additive, preserves $1$, and $e(dd')=(ed)d'=\theta(d)\theta(d')e$ proves multiplicativity.
\end{proof}

Put $R=R_P$ and $S=R_A$. By \eqref{eq:ranks} the two arrows through $W$ have rank one on each side. Their tensor product has left rank one by choosing a left basis of $M_{WP}$, and right rank one by choosing a right basis of $M_{QW}$. The same holds for the two arrows through $V$. Apply Lemma~\ref{lem:rankone} to these two paths. The resulting isomorphisms $R_P\to R_Q$ and $R_C\to R_A$ identify $R_Q$ with $R$ and $R_C$ with $S$ so that the two path bimodules are the regular bimodules of $R$ and $S$, respectively.

For the three arrows between vertices of unequal weights, \eqref{eq:weights} and \eqref{eq:ranks} give
\[
\begin{array}{c|ccc}
 &M_{AP}&M_{QA}&M_{PC}\\ \hline
 \text{left rank}&m&1&1\\
 \text{right rank}&1&m&m
\end{array}
\]
Choose a right basis $e$ of $M_{AP}$. The equality $se=e\alpha(s)$ defines a unital homomorphism $\alpha:S\to R$. Indeed $(st)e=e\alpha(s)\alpha(t)$, and additivity follows from that of the action. If $\alpha(s)=0$, then $sM_{AP}=0$, whence $s=0$ by left freeness. Similarly, left bases of $M_{QA}$ and $M_{PC}$ give embeddings $\beta,\gamma:S\to R$ via their right actions. Thus
\[
 M_{AP}\iso {}_\alpha R_R,\qquad
 M_{QA}\iso {}_R R_\beta,\qquad M_{PC}\iso {}_R R_\gamma ,
\]
where a subscript indicating a homomorphism means that the action on that side is restricted along it. Using the same $e$ in \eqref{eq:high} and \eqref{eq:low} we obtain
\begin{align}
 {}_R R_\beta\ox_S {}_\alpha R_R&\iso ({}_R R_R)^{\oplus m},\label{eq:twist1}\\
 {}_\alpha R_\gamma&\iso ({}_S S_S)^{\oplus m}.\label{eq:twist2}
\end{align}
In \eqref{eq:twist2} we used the multiplication map $x\ox y\mapsto xy$ on $ {}_\alpha R_R\ox_R {}_R R_\gamma$, with inverse $r\mapsto1\ox r$.

\begin{prop}\label{prop:normal}
Identify $S$ with $\alpha(S)\subseteq R$. There is a left $S$-basis $c_1,\ldots,c_m$ of $R$ such that
\begin{align}
 R\ox_S R&\iso R^{\oplus m}\quad\text{as $R$-bimodules},\label{eq:reg}\\
 R&=\bigoplus_{i=1}^m S c_i,\quad c_1=1,\quad sc_i=c_i s\quad(s\in S).\label{eq:b}
\end{align}
\end{prop}
\begin{proof}
Let $(b_1,\ldots,b_m)$ be the image of $1\ox1$ in \eqref{eq:twist1}. Since $x\ox y=x(1\ox1)y$, this vector generates $R^{\oplus m}$ as a bimodule. Some coordinate $b$ is a unit, for otherwise the generated bimodule is contained in $(\rad R)^{\oplus m}$. The relation $\beta(s)\ox1=1\ox\alpha(s)$ gives
\[
 \beta(s)b=b\alpha(s).
\]
Consequently right multiplication by $b$ is an isomorphism $ {}_R R_\beta\to {}_R R_\alpha$, with inverse right multiplication by $b^{-1}$. This proves \eqref{eq:reg}.

Under the inverse of \eqref{eq:twist2} let $f_i$ be the images of the standard basis vectors. They form a left $\alpha(S)$-basis of $R$ and $\alpha(s)f_i=f_i\gamma(s)$. If they were all nonunits, their left span would be contained in $\rad R$. Renumber so that $f_1$ is a unit and put $c_i=f_i f_1^{-1}$. Right multiplication by $f_1^{-1}$ preserves the left basis property. Moreover,
\[
 \alpha(s)c_i=f_i\gamma(s)f_1^{-1}=f_i f_1^{-1}\alpha(s)=c_i\alpha(s),
\]
as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:ten}]
Assume that a realization exists on the ball of radius four for \eqref{eq:B2}. The six sequences in \eqref{eq:six} give \eqref{eq:high} and \eqref{eq:low} with $m=2$. By Proposition~\ref{prop:normal} we have $R=S\oplus Sc_2$. Since $c_2$ commutes with $S$ and with itself, it commutes with every $s+tc_2$ with $s,t\in S$. Left and right multiplication by $c_2$ therefore agree on $R\oplus R$. They agree also on $R\ox_S R$ by \eqref{eq:reg}. Applying them to $1\ox1$ gives
\[
 c_2\ox1=1\ox c_2 .
\]
The map $R\ox_S R\to R\oplus R$ given by $x\ox(s+tc_2)\mapsto(xs,xt)$ is a left $R$-module isomorphism with inverse $(u,v)\mapsto u\ox1+v\ox c_2$. Our equality becomes $(c_2,0)=(0,1)$, contrary to $R\ne0$. A categorification would give such a realization by Lemma~\ref{lem:char}.
\end{proof}

\begin{example}\label{ex:quat}
The first identity \eqref{eq:reg} alone is possible for $m=2$. Take $R$ to be the real quaternions with $i^2=j^2=-1$ and $ij=k=-ji$, and take $S=\mathbb R+\mathbb R i$. The map
\[
 R\ox_S R\longrightarrow R\oplus R,\qquad
 x\ox y\longmapsto(xy,xiy)
\]
is balanced since $i$ commutes with $S$, and respects both outer actions. As $R=S\oplus Sj$, the left $R$-basis $1\ox1,1\ox j$ maps to $(1,i),(j,k)$. Subtracting $j(1,i)$ from the second vector yields $(0,2k)$. The two images form a left basis since $2k$ is invertible.
\end{example}

\section{The square condition}\label{sec:square}

\begin{lemma}\label{lem:dim}
Let $K$ be a field and let $E$ be a nonzero finite-dimensional $K$-algebra. If $E\ox_K E\iso E^{\oplus m}$ as $E$-bimodules with the outer actions on the tensor product, then $m$ is a square.
\end{lemma}
\begin{proof}
Let $k$ be an algebraic closure of $K$ and put $A=k\ox_K E$. Extending scalars gives
\[
 A\ox_k A\iso A^{\oplus m}\quad\text{as $A$-bimodules}.
\]
Indeed $\lambda\ox(x\ox y)$ corresponds to $(\lambda\ox x)\ox(1\ox y)$, with inverse $(\lambda\ox x)\ox(\mu\ox y)\mapsto\lambda\mu\ox(x\ox y)$.

Let $V$ be a simple left $A$-module, obtained by dividing $A$ by a maximal proper left ideal. Put $W=\End_k(V)$ with $(aTb)(v)=aT(bv)$ for $a,b\in A$, $T\in W$ and $v\in V$. We compute the dimension of the space of $k$-linear bimodule maps from either side of the last isomorphism to $W$. On $A\ox_k A$ such a map is determined by an arbitrary value $T$ at $1\ox1$, since the formula $x\ox y\mapsto xTy$ defines its inverse correspondence. On $A$ the value $T$ at $1$ must commute with the action of $A$, and each such $T$ gives the map $x\mapsto xT$. Thus
\[
 (\dim_k V)^2=\dim_k W=m\dim_k\End_A(V).
\]
Every $A$-endomorphism of the nonzero finite-dimensional space $V$ has an eigenvalue in $k$. Its eigenspace is a nonzero $A$-submodule, hence all of $V$. Consequently $\End_A(V)=k\,1_V$ and $m=(\dim_k V)^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:square}]
Start at the vertex $t$ containing $B_m$. Keep all summands outside $B_m$ fixed in the sequences \eqref{eq:seq}. They belong to $D_0$ in both rows. Lemma~\ref{lem:mut} and the radius bound give all the exchanges used in Sections~\ref{sec:arrow}--\ref{sec:ten}. Thus \eqref{eq:reg} and \eqref{eq:b} hold.

Let $Z$ be the center of $S$ and let $E=\{r\in R:rs=sr\text{ for all }s\in S\}$. Each element of $Z$ commutes with $S$ and the $c_i$, hence is central in $R$. Comparing coefficients in \eqref{eq:b}, we see that $\sum_i s_i c_i$ commutes with $S$ exactly when all $s_i$ belong to $Z$. Thus
\[
 E=\bigoplus_{i=1}^m Zc_i .
\]
Take the elements commuting with $S$ on both sides of \eqref{eq:reg}. On the right we obtain $E^{\oplus m}$. On the left, $1\ox c_j$ form a left $R$-basis by \eqref{eq:b}, so $c_i\ox c_j$ form a left $S$-basis. For every $s\in S$,
\[
 s(c_i\ox c_j)=c_is\ox c_j=c_i\ox sc_j=(c_i\ox c_j)s .
\]
Hence a linear combination in this basis commutes with $S$ exactly when its coefficients lie in $Z$. The natural map $E\ox_Z E\to R\ox_S R$ sends the $Z$-basis $c_i\ox c_j$ to these same tensors and identifies its domain with this subgroup. Both outer $E$-actions preserve the subgroup. We have proved an isomorphism of $E$-bimodules
\begin{equation}\label{eq:central}
 E\ox_Z E\iso E^{\oplus m}.
\end{equation}

Take a maximal ideal $\mathfrak m$ of the nonzero commutative ring $Z$. The algebra $(Z/\mathfrak m)\ox_Z E$ has dimension $m$ over $Z/\mathfrak m$ by the basis above. Tensoring \eqref{eq:central} with $Z/\mathfrak m$ gives the isomorphism of Lemma~\ref{lem:dim} for this algebra, so $m$ is a square.
\end{proof}

\subsection{A bound from the first row}

\begin{prop}\label{prop:res}
Suppose the matrix in the first row of \eqref{eq:paths} occurs as a principal submatrix at $t$ and the exchanges in the ball of radius $m+2$ about $t$ admit a realization. Put $\Delta=R_P/\rad R_P$. Then
\[
 m\le \dim_{Z(\Delta)}\Delta ,
\]
where $Z(\Delta)$ is the center of $\Delta$. In particular the six-vertex matrix obtained from this row at $m=2$ admits no realization with commutative $\Delta$.
\end{prop}
\begin{proof}
Passing to the opposite category replaces $\Delta$ by $\Delta^{\op}$ and preserves the dimension over its center. Use the first row to obtain \eqref{eq:high}. The first factor on the left is free of rank one on the left, and the second is free of rank one on the right. The tensor of these two basis elements therefore generates their tensor product as a bimodule. Transport the left action on the right side of \eqref{eq:high} along the isomorphism $R_P\to R_Q$ given by the path through $W$ in Lemma~\ref{lem:rankone}. This gives $R_P^{\oplus m}$ with its regular actions. Its quotient $\Delta^{\oplus m}$ is consequently generated by a single vector $(d_1,\ldots,d_m)$ as a $\Delta$-bimodule.

If $\sum_i z_i d_i=0$ with $z_i\in Z(\Delta)$, then the bimodule map
$\Delta^{\oplus m}\to\Delta$, $(x_i)\mapsto\sum_i z_i x_i$, vanishes on the generator. It is zero, and evaluation at each standard vector gives $z_i=0$. This proves the bound. For commutative $\Delta$ the right side is one.
\end{proof}

\section{Decomposable objects}\label{sec:packages}

A variable may also be represented by a finite direct sum. In this case we specify how the whole object occurs in an exchange.

\begin{prop}\label{prop:packages}
Suppose a seed contains the principal submatrix $B_m$. On the ball of radius $m+2$ about this seed, assign to each vertex a rigid family $(T_i)$ together with fixed objects $\mathcal D$ in one Krull--Schmidt extriangulated category $\C$. Rigidity includes the fixed objects. Repetition of indecomposable summands within and between objects is allowed. On each edge in direction $k$ replace only $X=T_k$ by $X^*$ and take two nonsplit extriangles \eqref{eq:pairs}. Suppose their middle terms, in some order, are isomorphic to
\[
 \bigoplus_{i\ne k}T_i^{[b_{ik}]_+}\oplus D_+,\qquad
 \bigoplus_{i\ne k}T_i^{[-b_{ik}]_+}\oplus D_-,
 \qquad D_\pm\in\add\mathcal D .
\]
Then $m$ is a perfect square.
\end{prop}

\begin{proof}
\emph{Endomorphism rings.}
Use \eqref{eq:RM}, deleting only the indicated labels. At a seed with all adjacent exchanges, $X$ cannot lie in the additive closure of the retained objects. Otherwise rigidity at the next seed gives $\mathbb E(X^*,X)=0$, splitting the first extriangle. Thus $R_X\ne0$.

In forming $R_X$, discard all indecomposable summands of $X$ isomorphic to summands of retained objects. Their identities vanish in the quotient. Write the remaining sum as $\bigoplus_a Y_a^{n_a}$ with the $Y_a$ pairwise nonisomorphic and indecomposable. Reduction of the diagonal blocks gives a surjection
\[
 R_X\longrightarrow\prod_a M_{n_a}(\Delta_a),\qquad
 \Delta_a=\End(Y_a)/\rad\End(Y_a).
\]
Indeed, a composite from $Y_a$ to itself through a different indecomposable type is a nonunit by the argument after \eqref{eq:RM}. This proves multiplicativity and kills the ideal of maps through retained objects. Arbitrary diagonal blocks lift.

This map detects units. On the remaining sum a matrix mapping to the identity has the form $1+H$. Each entry of $H$ between copies of the same $Y_a$ belongs to $\rad\End(Y_a)$, and the entries between different types are arbitrary. Its first diagonal entry $u$ is invertible. Eliminating the first row and column replaces a remaining entry $a_{ij}$ by $a_{ij}-a_{i1}u^{-1}a_{1j}$. For equal types at $i,j$ the correction lies in the radical, whether the first type agrees with them or differs. Induction proves invertibility. For a matrix with invertible image, lift the inverse and apply this argument to both products. In particular, a one-sided inverse in $R_X$ is two-sided, since this holds for square matrices over division rings.

\emph{Comparing paths.}
The approximation and exactness arguments of Lemmas~\ref{lem:maps} and~\ref{lem:lift} use only rigidity and the two extriangles. In Lemma~\ref{lem:arrow} count copies in the prescribed decompositions. If $Y$ occurs $r>0$ times in $L_X$, then $N_X\in\add J$ for $J=T\setminus\{X,Y\}$, whence $M_{YX}\iso R_Y^r\ne0$. If it is absent, $L_X\in\add J$ and $M_{YX}=0$. The dual calculation at $Y$ gives the right basis. Thus \eqref{eq:ranks} and Lemma~\ref{lem:orient} apply after the same choice of orientation.

For the two occurrences of $z=z_i$ in Lemma~\ref{lem:replace}, write the extriangles as $z\xrightarrow{f_j}L_j\to Y_j$, $j=1,2$. Here $L_j\iso p\oplus D_j$ with $D_j\in\add D_0$, since $z,p$ have equal weights. Both $f_j$ are left approximations by $\add(\{p\}\cup D_0)$. Write $sf_1=f_2$ and $tf_2=f_1$. Then
\[
 \begin{pmatrix}1&-t\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\s&1\end{pmatrix}
 \binom{f_1}{0}=\binom{0}{f_2}.
\]
Add the split extriangle $0\to L_2\xrightarrow{1}L_2$ to the first and $0\to L_1\xrightarrow{1}L_1$ to the second, ordering both middle terms as $L_1\oplus L_2$. By (ET3), the displayed automorphism and $1_z$ extend to a morphism of extriangles. Apply (ET3) to their inverses as well. Each composite has the form $(1,1,1+h)$. If $y$ is the second arrow and $\delta$ the extension, then $hy=0$ and $h^*\delta=0$. Writing $Z$ for the last object, the latter equality gives a morphism of extensions from $0\to Z\xrightarrow{1}Z$ with endpoint maps $0,h$. By (ET2) its middle map $k$ satisfies $h=yk$. Thus $h^2=0$ and both composites are invertible. It follows that $Y_1\oplus L_2\iso Y_2\oplus L_1$. Cancel $p$ by Krull--Schmidt to obtain $Y_1\oplus D_2\iso Y_2\oplus D_1$.

Hence $Y_1$ and $Y_2$ are isomorphic in $\C/[D_0]$. Lemma~\ref{lem:stable} and Proposition~\ref{prop:comp} use only the factorizations through the prescribed objects and the arrow bases. With $D'=D_0$, the middle ring and both arrow bimodules in \eqref{eq:stable}--\eqref{eq:stable2} are computed in this quotient. Its isomorphism $u:Y_1\to Y_2$ therefore transports the tensors by $y\ox x\mapsto yu^{-1}\ox ux$. This gives \eqref{eq:high} and \eqref{eq:low}. Lemma~\ref{lem:rankone} uses only that $ua=1$ implies $u$ is a unit, as proved above. We obtain \eqref{eq:twist1} and \eqref{eq:twist2} with $R=R_P$ and $S=R_A$.

\emph{A simple quotient.}
Choose a factor $A=M_n(\Delta)$ of the displayed product for $R$. Denote the composites of $\alpha,\beta,\gamma$ with $R\to A$ by the same letters. Apply $A\ox_R(-)\ox_R A$ to \eqref{eq:twist1}, using $A\ox_R A\iso A$ by multiplication, with inverse $a\mapsto a\ox1$ since $R\to A$ is onto. Project the images of the standard vectors under the inverse of \eqref{eq:twist2} to $f_j\in A$. We get
\begin{gather}
 A_\beta\ox_S {}_\alpha A\iso A^{\oplus m}\quad\text{as $A$-bimodules},\label{eq:simpletensor}\\
 A=\sum_j\alpha(S)f_j=\sum_j f_j\gamma(S),\qquad
 \alpha(s)f_j=f_j\gamma(s).\label{eq:spanf}
\end{gather}
For $\rho=\alpha,\beta,\gamma$ let $V_\rho$ be the $(S,\Delta)$-bimodule of columns $\Delta^n$ with left $S$-action through $\rho$. Choose a nonzero subbimodule $W$ of $V_\gamma$ of least right dimension. It is simple. Since any nonzero column can be mapped to any column by a matrix, \eqref{eq:spanf} gives
$V_\alpha=AW=\sum_j f_jW$.
Each nonzero image is simple and isomorphic to $W$. Retaining successively those images with zero intersection with the preceding sum gives a direct sum of copies of $W$.

The map $V_\gamma\to V_\alpha^{\oplus m}$ given by $v\mapsto(f_jv)_j$ is injective since $1\in\sum_j\alpha(S)f_j$. Every subbimodule of a finite direct sum of copies of $W$ is again such a sum. Indeed, choose a maximal collection of summands whose sum meets the submodule trivially. Each remaining simple summand meets the sum of these two submodules nontrivially by maximality and hence lies in it. Projection along the chosen summands now expresses the submodule as a sum of images of $W$. Comparing right dimensions yields $V_\gamma\iso V_\alpha$.

Write $(b_i)_i$ for the image of $1\ox1$ in \eqref{eq:simpletensor}. Then $\beta(s)b_i=b_i\alpha(s)$. The left $A$-linear map
\[
 A^{\oplus m}\longrightarrow A_\beta\ox_S {}_\alpha A,\qquad
 (x_j)_j\longmapsto\sum_j x_j\ox f_j
\]
is onto by the first spanning equality in \eqref{eq:spanf}. Composing with \eqref{eq:simpletensor} gives right multiplication on rows by the matrix $T$ with $T_{ji}=b_i f_j$. This surjective endomorphism is bijective by finite left $\Delta$-dimension. Its inverse is left $A$-linear, so $T$ is invertible over $A$. Acting on block columns, each row of $T$ maps $(\Delta^n)^m$ onto $\Delta^n$. Thus $\sum_i b_i V_\alpha=V_\beta$. As before $V_\beta\iso V_\alpha$.

\emph{The centralizer.}
The two isomorphisms are invertible matrices $h,k\in A$ satisfying
$\alpha(s)h=h\gamma(s)$ and $\beta(s)k=k\alpha(s)$. Put $B=\alpha(S)$, $K=Z(A)=Z(\Delta)I_n$ (a field) and $E=C_A(B)$, the centralizer of $B$ in $A$. Since $f_jh^{-1}\in E$, multiplying \eqref{eq:spanf} on the right by $h^{-1}$ gives $A=BE$, with products denoting finite sums. Right multiplication by $k$ identifies $A_\beta$ with $A_\alpha$. Balancing over $S$ now amounts to balancing over $B$, giving
\[
 A\ox_B A\iso A^{\oplus m}.
\]
An $A$-bimodule map from the left side to $A$ has the form $x\ox y\mapsto xey$ for a unique $e\in E$, its value at $1\ox1$. On the right these maps form $K^m$ since a bimodule endomorphism of $A$ is multiplication by a central element. Hence the coordinate maps of the isomorphism correspond to a $K$-basis $e_1,\ldots,e_m$ of $E$.

The two actions of $c\in K$ agree on $A^{\oplus m}$, so $1\ox c=c\ox1$ in $A\ox_B A$. Thus $1\ox bce_j=bc\ox e_j$ for $b\in B$. Since $A=BE$, the tensors $1\ox e_j$ generate on the left. As for $T$, the resulting surjection on rows of length $m$ over $A$ is invertible, now with matrix $(e_i e_j)_{ji}$. Its inverse commutes with $bI_m$ for every $b\in B$, so belongs to $M_m(E)$. Consequently
\[
 E\ox_K E\longrightarrow E^{\oplus m},\qquad x\ox y\longmapsto(xe_i y)_i
\]
is an isomorphism of $E$-bimodules, since its matrix on the left basis $1\ox e_j$ is the same matrix. Lemma~\ref{lem:dim} proves the assertion.
\end{proof}

If each middle term is a sum of whole retained objects and an object of $\add\mathcal D$, a multiplicative character as in Lemma~\ref{lem:char}, equal to $1$ on $\add\mathcal D$, forces the prescribed multiplicities. Indeed, one compares the monomials of these decompositions. A split extriangle would already contribute $\chi(X)\chi(X^*)$ from its middle term, forcing the other monomial to vanish. Thus Proposition~\ref{prop:packages} applies.

\section{A three-cycle and stable morphism spaces}\label{sec:growth}

\subsection{A filtration by compositions}
Let $\C$ be a $k$-linear Krull--Schmidt extriangulated category over a field $k$.
Let $\mathcal T$ be the additive closure of a family of pairwise nonisomorphic indecomposables with $\E(\mathcal T,\mathcal T)=0$.
Select finitely many members $T_i$, $i\in I$, and let $\mathcal D$ be the additive closure of the others.
For each $i\in I$ suppose there are exchange conflations
\begin{equation}\label{eq:gpair}
 T_i^*\xrightarrow{a_i}N_i\xrightarrow{p_i}T_i,\qquad
 T_i\longrightarrow L_i\xrightarrow{q_i}T_i^*
\end{equation}
with middle terms in the additive closure of the retained objects.
Assume that replacing $T_i$ by $T_i^*$ gives a rigid family.
Write $[Y:T_j]$ for the multiplicity of $T_j$ in $Y$ and put
\[
 A_{ji}=[N_i:T_j],\quad C_{ji}=[L_i:T_j],\qquad
 B=A-C,\quad P=[B]_+,\quad Q=[-B]_+ .
\]
Here the positive part is taken entrywise. The two middle terms may have summands in common.

Work in $\HH=\mathcal T/[\mathcal D]$. Let $J$ be the ideal generated by the maps between distinct selected objects and let $J^0$ consist of all morphisms.
Fix $s\in I$. For $Y\in\mathcal T$ write $H_Y=\HH(T_s,Y)$ and $J_Y^r=J^r(T_s,Y)$.
Set
\[
 F_i(n)=\dim_k(H_{T_i}/J_{T_i}^{n+1})\quad(n\ge0),\qquad F_i(n)=0\quad(n<0).
\]
Then $F_i(0)=0$ for $i\ne s$, and $F_s(0)>0$ since the identity of $T_s$ cannot factor through a sum of the other indecomposables.

\begin{prop}\label{prop:net}
Suppose $h=F_s(0)$ is finite. Then all $F_i(n)$ are finite and
\begin{equation}\label{eq:netgrowth}
 F_i(n)\ge F_i(0)+\sum_j P_{ji}F_j(n-1)-\sum_j Q_{ji}F_j(n-2)\quad(n\ge0).
\end{equation}
If some $0<t<1$ and real column $u\ge0$ with $u_s>0$ satisfy
\[
 (1-tP+t^2 Q)u\le0,
\]
then at least one $\HH(T_s,T_i)$ is infinite-dimensional.
\end{prop}
\begin{proof}
First, for $X\in\mathcal T$ the sequence
\begin{equation}\label{eq:gfrag}
 \HH(X,L_i)\xrightarrow{(a_iq_i)\circ-}
 \HH(X,N_i)\xrightarrow{p_i\circ-}\HH(X,T_i)
\end{equation}
is exact at the middle. Indeed, if $p_i b=vw$ in $\C$ with $w:X\to D$ and $D\in\mathcal D$, the right approximation gives $v=p_iv'$.
Thus $b-v'w$ factors through $a_i$. Every map $X\to T_i^*$ lifts through $q_i$ since $\E(X,T_i)=0$, including when $X=T_i$.
This proves the kernel inclusion, and $p_i a_i=0$ gives the reverse inclusion.

For each $r\ge0$ we have
\begin{equation}\label{eq:glast}
 J_{T_i}^{r+1}=p_iJ_{N_i}^r .
\end{equation}
Indeed, every surviving component of $p_i$ goes from a different vertex to $i$.
Conversely, expand a composite in $J^{r+1}$ into sums of composites between individual $T_j$. Each passes from one vertex to another at least $r+1$ times.
Combine its last such map and all subsequent endomorphisms into a map $T_j\to T_i$, $j\ne i$. Lift this map through $p_i$ by right approximation.
The preceding composite still changes vertices at least $r$ times.

For $n\ge1$, \eqref{eq:glast} gives a surjection
\[
 H_{N_i}/J_{N_i}^n\twoheadrightarrow J_{T_i}^1/J_{T_i}^{n+1}.
\]
Its source has dimension $\sum_j A_{ji}F_j(n-1)$ and its target has codimension $F_i(0)$ in $H_{T_i}/J_{T_i}^{n+1}$. This proves finiteness by induction.
If $p_i b\in J_{T_i}^{n+1}$, subtract from $b$ an element of $J_{N_i}^n$ with the same image by \eqref{eq:glast}.
Thus by \eqref{eq:gfrag} the kernel is the image of $a_iq_i$ on $H_{L_i}$ modulo $J_{N_i}^n$.

On $J_{L_i}^{n-1}$ only the blocks from $T_j$ to itself can contribute to this image.
Such a block acts from $C_{ji}$ copies to $A_{ji}$ copies of $J_{T_j}^{n-1}/J_{T_j}^n$.
Writing $K_{ji}=\min(A_{ji},C_{ji})$, we obtain the upper bound
\[
 \sum_j K_{ji}\bigl(F_j(n-1)-F_j(n-2)\bigr)+\sum_j C_{ji}F_j(n-2)
\]
for the kernel dimension. The second sum is the dimension of $H_{L_i}/J_{L_i}^{n-1}$.
Subtracting this bound gives \eqref{eq:netgrowth} since $A-K=P$ and $C-K=Q$.
For $n=0$ equality holds.

If all the $H_{T_i}$ were finite-dimensional, the row
$F(t)=\sum_{n\ge0}(F_i(n))_{i\in I}t^n$ would converge.
Multiplying \eqref{eq:netgrowth} by $u_it^n$ and summing gives
\[
 0\ge F(t)(1-tP+t^2Q)u\ge h u_s/(1-t)>0 .
\]
\end{proof}

Assume as above that $h=F_s(0)$ is finite. For the matrix \eqref{eq:three}, or its negative, take $u=(1,1,1)^{\mathsf T}$ and $t=1/2$. Both $Pu$ and $Qu$ equal $4u$.
More precisely, $f_n=\sum_i F_i(n)$ satisfies
\begin{equation}\label{eq:gthree}
 f_n-4f_{n-1}+4f_{n-2}\ge h,\qquad f_n\ge (n2^{n+1}+1)h \qquad(n\ge0).
\end{equation}
Indeed $d_n=f_n-2f_{n-1}$ satisfies $d_{-1}=0$ and $d_n\ge2d_{n-1}+h$, whence $d_n\ge(2^{n+1}-1)h$. Summing $f_n=\sum_{r=0}^n 2^{n-r}d_r$ gives the bound.

\subsection{Multiplicities in a cluster structure}
In the setting of \cite[Definitions 2.12, 2.14, 2.16, 2.45 and 2.55--2.56]{GP}, take a reachable cluster-tilting subcategory $\mathcal T$.
It is rigid and contains all projective-injectives, since it equals its first extension orthogonal on either side.
The stable category, obtained by factoring out the projective-injectives, is Hom-finite.
Each nonprojective indecomposable $X\in\mathcal T$ has an indecomposable replacement $X^*$ with two nonsplit conflations as in \eqref{eq:gpair}. The new subcategory is again cluster-tilting.

Write $\mathfrak r$ for the radical of $\mathcal T$. Its components between indecomposables are the nonisomorphisms, extended to sums by matrices.
Set $\operatorname{irr}=\mathfrak r/\mathfrak r^2$ and $\Delta_U=\End(U)/\rad\End(U)$ for each indecomposable $U$.
The rows are indexed by all indecomposables $U$ of $\mathcal T$ up to isomorphism and the columns by the nonprojective ones $X$. By \cite[Definition 2.39]{GP}, $b_{UX}$ is the right $\Delta_U$-dimension of $\operatorname{irr}(U,X)$ minus the left $\Delta_U$-dimension of $\operatorname{irr}(X,U)$.
Our arrows follow the sign of $b_{UX}$, opposite to the Gabriel quiver convention of \cite{GP}. Definition~2.56 there requires Fomin--Zelevinsky mutation of the matrices and absence of loops and two-cycles at the mutable positions in each reachable subcategory. The latter condition means $\operatorname{irr}(X,X)=0$ and at most one of these two spaces is nonzero for any $U$.

\begin{lemma}\label{lem:girred}
For any such $U,X$ and the middle terms $N_X,L_X$ of \eqref{eq:pairs} one has
$[N_X:U]=[b_{UX}]_+$ and $[L_X:U]=[-b_{UX}]_+$.
\end{lemma}
\begin{proof}
Let $\mathcal V$ be generated additively by the indecomposables of $\mathcal T$ other than $X$.
The ring $R=\End(X)/[\mathcal V]$ is local and finite-dimensional, being a quotient of the stable endomorphism ring.
The equality $\mathfrak r(X,X)=\mathfrak r^2(X,X)$ implies $\rad R=(\rad R)^2$, since only composites through $X$ survive.
Thus $\rad R=0$. Indeed, if a minimal finite set of right generators of $\rad R$ were nonempty, its last member could be written in these generators with all coefficients in $\rad R$. Moving its own term to the left gives a unit coefficient, contradicting minimality.

For the right approximation $p:N_X\to X$, one has
\[
 p\Hom(U,N_X)=\mathfrak r(U,X),\qquad
 p\mathfrak r(U,N_X)=\mathfrak r^2(U,X).
\]
The first equality follows by approximation when $U\not\iso X$ and by $\rad R=0$ and approximation when $U\iso X$. The second follows by factoring the last map of each radical composite using the first equality, and by $p\in\mathfrak r$.
The kernel of $\Hom(U,p)$ consists of maps factoring through $X^*\to N_X$.
As $X^*$ is indecomposable and lies outside $\mathcal T$ by rigidity and nonsplitting, each such map belongs to $\mathfrak r(U,N_X)$.
Consequently
\[
 \Hom(U,N_X)/\mathfrak r(U,N_X)\iso \operatorname{irr}(U,X).
\]
The left side has one copy of the right regular $\Delta_U$-module per copy of $U$ in $N_X$. Dually, $\Hom(L_X,U)/\mathfrak r(L_X,U)\iso\operatorname{irr}(X,U)$ as left $\Delta_U$-modules.
The difference of these dimensions is $b_{UX}$, and their minimum is zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:growth}]
Select the three objects of the given principal submatrix. By Lemma~\ref{lem:girred}, $A-C$ is \eqref{eq:three}.
All projective-injectives belong to $\mathcal D$, so the spaces $\HH(T_s,T_i)$ are quotients of finite-dimensional stable morphism spaces. This contradicts \eqref{eq:gthree}.
\end{proof}

\begin{cor}\label{cor:gproj}
Suppose \eqref{eq:gpair} holds under the hypotheses at the start of this section, with $A=P$, $C=Q$ and $B$ as in \eqref{eq:three}. If all extension spaces are finite-dimensional, no selected object admits a deflation from a projective or an inflation into an injective.
\end{cor}
\begin{proof}
Suppose $K\to D\to T_s$ is a conflation with $D$ projective. Enlarge the ideal $[\mathcal D]$ by the maps factoring through $D$. Each $T_i$ is nonprojective, since otherwise $p_i$ would split and $T_i$ would be a summand of retained objects. Thus its identity survives by locality and Krull--Schmidt decomposition.
Maps from $D$ to $T_i$ lift through $p_i$ by projectivity, so \eqref{eq:gfrag} and the filtration proof still apply in this quotient.

If $\delta\in\E(T_s,K)$ is the class of the conflation, the map $\End(T_s)\to\E(T_s,K)$ given by $b\mapsto b^*\delta$ has kernel consisting of maps that lift through $D\to T_s$. Indeed, when $b^*\delta=0$, apply (ET2) with endpoints $1_K,b$ from the split extension to this conflation. The middle map restricted to $T_s$ is a lift of $b$.
This kernel is contained in the enlarged ideal, so $H_{T_s}$ is a quotient of the image in $\E(T_s,K)$ and is finite-dimensional.
With indices modulo three, the right approximations give surjections
$H_{T_s}^{\,4}\twoheadrightarrow H_{T_{s+1}}$ and
$H_{T_{s+1}}^{\,4}\twoheadrightarrow H_{T_{s+2}}$.
This contradicts \eqref{eq:gthree}. The opposite category reverses the cycle and gives the assertion for injectives.
\end{proof}

\section{Quantum exchanges and characters}\label{sec:quantum}

\subsection{Seeds}
We use the normalization of \cite{BZ} with $v=q^{1/2}$. Initially $v$ is an indeterminate. For $l\ge n$ let $\widetilde B$ be an integral $l\times n$ matrix with principal part $B$ in the first $n$ rows. The last $l-n$ positions are frozen. A skew-symmetric integral $l\times l$ matrix $\Lambda$ is compatible if $\widetilde B^{\mathsf T}\Lambda=(D\ \ 0)$ for a positive diagonal $D$. Then $DB$ is skew-symmetric by multiplication on the right by $\widetilde B$. For the standard columns $e_i$ of $\ZZ^l$, the quantum torus has basis $X^u$, $u\in\ZZ^l$, over $\ZZ[v^{\pm1}]$, and
\[
 X^uX^w=v^{u^{\mathsf T}\Lambda w}X^{u+w}.
\]
This rule is associative by bilinearity. In particular $X^{-u}$ is the inverse of $X^u$. Multiplying the least terms in a translation-invariant total order on $\ZZ^l$ shows that the product of two nonzero sums is nonzero. We work in the ambient division ring of fractions as in \cite[\S 4]{BZ}.

At each seed write $M(u)$ for its normalized monomials, with $M(u)=X^u$ initially. Put $T_i=M(e_i)$. The $T_i$ in this section denote torus variables. For $k\le n$ let $b$ be column $k$ of the current $\widetilde B$. The variable replacing $T_k$ is
\[
 T'_k=M(-e_k+[b]_+)+M(-e_k+[-b]_+).
\]
The other variables are unchanged. In the current torus this gives
\begin{equation}\label{eq:qex}
 T_k T'_k=\sum_{\epsilon=\pm1} v^{e_k^{\mathsf T}\Lambda[\epsilon b]_+}M([\epsilon b]_+).
\end{equation}
The matrix mutates by \eqref{eq:mut}, now for all $l$ rows. More explicitly,
\begin{equation}\label{eq:ef}
 \widetilde B'=E\widetilde B F,\qquad \Lambda'=E^{\mathsf T}\Lambda E,
\end{equation}
where $E$ is $I_l$ with column $k$ replaced by $-e_k+[-b]_+$, and $F$ is $I_n$ with row $k$ replaced by $(-\delta_{kj}+[b_{kj}]_+)_{j=1}^n$. Here $\delta_{kj}$ denotes the Kronecker delta. Both matrices square to the identity. For $i,j\ne k$ the increment in $E\widetilde B F$ is
$[-b_{ik}]_+ b_{kj}+b_{ik}[b_{kj}]_+$, which is the increment of \eqref{eq:mut}. The signs in row and column $k$ reverse. Moreover
\[
 (\widetilde B')^{\mathsf T}\Lambda'=F^{\mathsf T}(D\ \ 0)E=(D\ \ 0)
\]
since $d_j[-b_{jk}]_+=d_k[b_{kj}]_+$ for $1\le j\le n$, $j\ne k$. The two summands defining $T'_k$ have identical commutation factors with every $T_j$, $j\ne k$, because $b^{\mathsf T}\Lambda e_j=0$. Hence their new commutation form is $\Lambda'$.

For clarity, the normalized monomial of exponent $u$ in any such tuple has ordered expression
\[
 M(u)=v^{-\sum_{i<j}u_i u_j\Lambda_{ij}}T_1^{u_1}\cdots T_l^{u_l}.
\]
The new monomials remain independent. In a finite dependence multiply on the right by a power of $T'_k$ making its exponents nonnegative. Group the terms by this exponent $a$, with coefficients in the torus on the unchanged variables. Reordering introduces only powers of $v$, so the independence of the unchanged monomials gives a nonzero coefficient for every nonempty group after like terms are collected. As a Laurent polynomial in $T_k$ each nonzero group has degree $-a$ alone, since $T'_k$ is nonzero and has degree $-1$. The groups are therefore independent. Formula \eqref{eq:qex} recovers $T_k$ in the division ring generated by the new tuple. This argument works also over $\mathbb R$ at any $v>0$. The quantum cluster algebra is generated by the mutable variables on the tree and the frozen variables and their inverses over the coefficient ring. The Laurent phenomenon \cite[Corollary 5.2]{BZ} gives a Laurent expansion in the initial torus. Its specializations satisfy the same identities by induction using \eqref{eq:qex} and the nonvanishing just proved.

For any $B$ and symmetrizer $D$ the principal coefficients used here are
\begin{equation}\label{eq:principal}
 \widetilde B=\binom{B}{I_n},\qquad
 \Lambda=\begin{pmatrix}0&-D\\D&-DB\end{pmatrix}.
\end{equation}
The bottom block of the form is skew-symmetric and the product is
$\widetilde B^{\mathsf T}\Lambda=(D\ \ {-B^{\mathsf T}D-DB})=(D\ \ 0)$.

\subsection{Strong quantum additive categorifications}
We retain the objects, replacements and maps of Definition~\ref{def:real}, with condition \eqref{eq:terms} replaced by the following quantum character rule. A character on isomorphism classes of sums of objects from individual clusters sends the mutable summands to their current variables. A sum of summands from a single cluster has value $v^a M(u)$ for some integer $a$, where the mutable coordinates of $u$ are their multiplicities. Fixed summands contribute only frozen monomials and powers of $v$. At each edge the ordered product of the characters of the old and new objects is the sum of the characters of the two middle terms multiplied by possibly different powers of $v$. We call such a realization on the whole tree a \emph{strong quantum additive categorification}. As in Lemma~\ref{lem:maps}, rigid exchange conflations supply the required maps.

\begin{proof}[Proof of Corollary~\ref{cor:strong}]
Compatibility implies that $b\ne0$, so the two exponents on the right of \eqref{eq:qex} are distinct. Linear independence in the current quantum torus forces the same unordered pair of exponents for the middle terms. Deleting frozen coordinates gives \eqref{eq:terms}. Theorem~\ref{th:square} applies to the principal part, with the same radius. In particular the construction \eqref{eq:principal} with \eqref{eq:B2} gives the rank ten example.
\end{proof}

\subsection{Weak realizations in one torus}
Fix a positive real $v$ and a finite-dimensional algebra over a finite field. List its simple left modules up to isomorphism and denote the vector of composition multiplicities of a module $U$ by $[U]$. A \emph{weak realization} here assigns to each noninitial cluster variable $Y$ a finite-dimensional module $M_Y$ and expresses $Y$ in the initial torus as
\begin{equation}\label{eq:weak}
 Y=\sum_{U\subseteq M_Y}\omega_Y(U)X^{h_Y+H[U]} .
\end{equation}
The sum runs over all submodules, with each $\omega_Y(U)>0$. The algebra and the integral linear map $H:\ZZ^s\to\ZZ^l$ are fixed, where $s$ is the number of simple classes. The vector $h_Y\in\ZZ^l$ and the weights may be chosen separately for each $Y$, even for isomorphic modules. Submodules of the same class may have different weights. This condition abstracts the exponents and positivity of submodule counts in \cite[(1.1)]{Rup} and \cite[\S 4]{CXX}. Section~\ref{sec:width} treats the resulting convex hulls. Section~\ref{sec:count} treats another version, with more general categories and a common power of $v$ for all subobjects of a given class.

\section{Widths of submodule polytopes}\label{sec:width}

\subsection{Repeated mutations of a four-cycle}
We use a variation of the four mutations in \cite[Lemma~2.14]{FIL}. All six positions, in the order $1,2,3,4,i,j$, are mutable. Set
\begin{equation}\label{eq:G}
 G=\begin{pmatrix}
0&2&0&-3&-1&0\\
-2&0&3&0&0&2\\
0&-3&0&2&0&0\\
3&0&-2&0&0&0\\
1&0&0&0&0&1\\
0&-2&0&0&-1&0
\end{pmatrix},
\qquad
\Lambda=\begin{pmatrix}
0&-2&0&-3&4&0\\
2&0&3&0&0&-2\\
0&-3&0&-4&6&0\\
3&0&4&0&0&-3\\
-4&0&-6&0&0&5\\
0&2&0&3&-5&0
\end{pmatrix}.
\end{equation}
Multiplication gives $G^{\mathsf T}\Lambda=I_6$, so $G^{-1}=-\Lambda$. After $w_r=(1,3,2,4)^r$, the first four positions have their initial submatrix. The last two rows are
\begin{equation}\label{eq:lastrows}
 (2r+1,-2r,0,0,0,a_r),\qquad (0,u_r,-v_r,0,-a_r,0),
\end{equation}
where $(u_0,v_0,a_0)=(-2,0,1)$ and
\begin{equation}\label{eq:growthrec}
 u_{r+1}=3v_r-u_r,\qquad v_{r+1}=3u_{r+1}-v_r,\qquad
 a_{r+1}=a_r+(2r+2)u_{r+1}.
\end{equation}

Indeed, mutations at $1,3$ reverse the four-cycle. The increments of $b_{24}$ are $-2\cdot 3$ and $3\cdot 2$. There is no edge between $1$ and $3$. Mutations at $2,4$ restore the cycle by the same cancellation at $b_{13}$. For clarity, put $u'=3v_r-u_r$. Formula~\eqref{eq:mut} gives the following first four entries of the two rows.
\[
\begin{array}{c|cc}
 \text{additional mutations}& i&j\\ \hline
 1,3 &(-2r-1,\,-2r+2(2r+1),\,0,\,0)&(0,\,u_r-3v_r,\,v_r,\,0)\\
 1,3,2,4 &(-2r-1+2(2r+2),\,-2r-2,\,0,\,0)&(0,\,u',\,v_r-3u',\,0)
\end{array}
\]
Here $v_r\ge0$ and $u'>0$. At the first step $u_1=2$, $v_1=6$. If $v_r>u_r>0$, then $u'>2v_r$ and $3u'-v_r>u'$, proving the signs by induction. Only the mutation at $2$ changes $b_{ij}$, since at each other mutation one of the two incident entries is zero. At $2$ the two entries are $2r+2$ and $u'$. This proves \eqref{eq:lastrows} and \eqref{eq:growthrec}. In particular,
\begin{equation}\label{eq:arbound}
 v_r>u_r>0,\qquad a_r=a_{r-1}+2r u_r>2r u_r\qquad(r\ge1).
\end{equation}

\subsection{A projection of the Laurent support}
Let $Z$ be the last two rows of $G^{-1}$ and give $X^d$ degree $Zd$. The Newton polytope of a Laurent polynomial is the convex hull of its exponents with nonzero coefficient. For $r\ge1$ let $V_r$ be the variable introduced by the last mutation in $(w_r,i,j)$.

\begin{lemma}\label{lem:triangle}
The image under $Z$ of the Newton polytope of $V_r$ is a translate of
\[
 \operatorname{conv}\{(0,0),(a_r,0),(a_r,1)\}.
\]
\end{lemma}
\begin{proof}
For two independent central indeterminates $s_1,s_2$, rescale each $X^d$ by $s_1^{(Zd)_1}s_2^{(Zd)_2}$. Additivity of degree makes this an automorphism of the quantum torus after adjoining $s_1^{\pm1},s_2^{\pm1}$. It extends to the division ring of fractions. A homogeneous element of degree $(a,b)$ is multiplied by $s_1^as_2^b$. Nonzero homogeneous elements of pairwise distinct degrees are linearly independent over the original scalar field, by comparing powers of $s_1,s_2$. Thus the degrees occurring in a Laurent polynomial are precisely the images of its support under $Z$.

At a seed with homogeneous variables let $Z_t$ be the matrix of their degrees and $B_t$ its exchange matrix. Initially
\[
 ZG=\begin{pmatrix} e_i^{\mathsf T}\\ e_j^{\mathsf T}\end{pmatrix}.
\]
Suppose $Z_t B_t=ZG$. If $k\ne i,j$, the two terms in \eqref{eq:qex} have the same degree since $Z_t B_t e_k=0$. Dividing by the old variable gives the new degree matrix $Z_t E$ of \eqref{eq:ef}. As $E^2=I$ and $F$ changes only row $k$ of the identity, $(Z_t E)(EB_tF)=ZG$. This proves homogeneity and the identity throughout $w_r$.

At $i$ the new variable is the sum of two nonzero homogeneous fractions. The term from the positive part of the column has degree $(1,0)$ higher than that from the negative part. Use the latter degree in column $i$ of $Z'=Z_t E$, with $E,F$ now taken at $i$. For $B'=EB_tF$, we obtain
\[
 Z'B'e_j=ZGFe_j=ZG(e_j+a_r e_i)=(a_r,1)^{\mathsf T},
 \qquad b'_{ij}=-a_r.
\]
Hence the negative term for the mutation at $j$ contains $a_r$ copies of the new variable at $i$, and the positive term contains none. Subtract the degree obtained by taking the lower degree in each of these copies, including the common division by the old variable at $j$. The negative term then has degrees among $(h,0)$ for $0\le h\le a_r$. Each extreme occurs in a unique product of the chosen homogeneous components. Both products are nonzero in the division ring. The positive term has degree $(a_r,1)$ and is nonzero. Thus the three vertices survive. The quantum Laurent phenomenon \cite[Corollary~5.2]{BZ} puts $V_r$ in the initial torus. The calculation also holds at a positive real value of $v$. The Laurent exchange identities specialize, and the two exchange monomials in each current torus have distinct exponents since its exchange matrix is invertible.
\end{proof}

\subsection{A width inequality}
For a finite length object $M$ write $[M]$ for its vector of composition multiplicities and $\ell(M)$ for its length. Let $x,y$ be two real linear forms on these vectors, with $x(U)=x([U])$ and $y(U)=y([U])$. Write
\[
 P(M)=\operatorname{conv}\{(x(U),y(U)): U\subseteq M\}.
\]
Denote the ranges of the two coordinates on $P(M)$, measured by maximum minus minimum, by $w_x,w_y$. Write $w_x^+$ for the horizontal width of the face on which $y$ is maximal.

\begin{lemma}\label{lem:width}
Let $\mathcal B$ be a length abelian category with finitely many simple isomorphism classes. Suppose that each simple $S$ with $y(S)>0$ is a quotient of a projective object and each simple $S$ with $y(S)<0$ is a subobject of an injective object. Then there is a constant $C$ independent of $M$ such that
\begin{equation}\label{eq:width}
 w_x\le w_x^+ + C w_y .
\end{equation}
\end{lemma}
\begin{proof}
If $y$ is zero the two horizontal widths agree. Otherwise put
$\delta=\min_{y(S)\ne0}|y(S)|$ and $b=\max_S |x(S)|$ over the simple classes. Choose one projective and one injective as required for each respective class. Let $p$ and $q$ be the largest lengths of the chosen projectives and injectives, respectively, using zero for an empty family.

Among the subobjects attaining the maximum of $y$, choose $A$ of least length. Each simple quotient $S$ of $A$ satisfies $y(S)>0$, by considering the kernel of $A\to S$. Thus
\[
 \delta\ell(A/\rad A)\le y(A)-y(\rad A)\le w_y ,
\]
where $\rad A$ is the intersection of the maximal subobjects of $A$. The quotient is semisimple, since a finite intersection suffices by finite length and the quotient embeds in the corresponding sum of simples. Lift the chosen projective epimorphisms onto its simple summands to maps into $A$. Their images generate $A$, since a proper sum of images would lie in a maximal subobject. Hence $\ell(A)\le p w_y/\delta$.

In $M/A$ take the largest subobject $B/A$ whose composition factors all have $y$-value zero. It exists since this property is closed under sums and lengths are bounded. Every subobject between $A$ and $B$ maximizes $y$. Every simple subobject $S$ of $M/B$ satisfies $y(S)<0$. Otherwise its preimage in $M$ increases $y$ or contradicts the choice of $B/A$. The socle $L$ of $M/B$, the sum of its simple subobjects, is semisimple. Comparing its preimage with $B$ gives $\delta\ell(L)\le -y(L)\le w_y$. Embed $L$ in the direct sum of the chosen injectives for its simple summands. Extend this map to $M/B$. The extension is monic since every nonzero kernel would contain a simple subobject. Hence $\ell(M/B)\le q w_y/\delta$.

For any subobject $U$ of $M$, additivity gives
\[
 x(U)=x(U\cap A)+x(A+(U\cap B))-x(A)+x((U+B)/B).
\]
Indeed, $(U\cap B)/(U\cap A)\iso (A+(U\cap B))/A$ and $U/(U\cap B)\iso (U+B)/B$. The second term ranges over an interval of length at most $w_x^+$. For any two subobjects of $Q$ the absolute difference of their $x$-values is at most $b\ell(Q)$, by bounding each multiplicity difference by the corresponding multiplicity in $Q$. Applying this to $A$ and $M/B$ proves \eqref{eq:width} with $C=b(p+q)/\delta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:width}]
The lemma applies to finite-dimensional modules over a finite-dimensional algebra. Each $V_r$ is noninitial by Lemma~\ref{lem:triangle}, since an initial variable has just one exponent. Each simple is a quotient of the regular module, so there are finitely many simple classes. Dualizing the same assertion for right modules embeds each simple left module in the dual of the right regular module. This dual is injective since maps into it identify by evaluation at $1$ with linear functionals.

If a fixed linear map $H$ and translations realized the Newton polytopes, take the two rows of $ZH$ as $x,y$. Translations preserve all three widths. Lemma~\ref{lem:triangle} gives $w_x=a_r$, $w_x^+=0$ and $w_y=1$ for the objects assigned to $V_r$. By \eqref{eq:width}, $a_r\le C$ for all $r$, contrary to \eqref{eq:arbound}.
\end{proof}

\begin{cor}\label{cor:weak}
The seed \eqref{eq:G} admits no weak realization by \eqref{eq:weak} over a fixed finite-dimensional algebra with positive weights. With six simple classes the obstruction also holds for arbitrary class coefficients that vanish on empty classes and are nonzero on classes represented by exactly one submodule.
\end{cor}
\begin{proof}
Positive weights preserve the convex hull even when different classes give the same exponent. For the second assertion, the exponent differences of the six one-step variables are the columns of $G$. All belong to the image of $H$. Thus $H$ has rank six and is injective. Every vertex of a submodule polytope is attained by a unique submodule \cite[\S 3.2]{BKT}. Indeed, if $[U]=[U']$ is that vertex, then
\[
 2[U]=[U+U']+[U\cap U'] .
\]
Extremality forces both classes on the right to equal $[U]$. Equality of lengths gives $U=U'$. Hence every vertex survives, and Theorem~\ref{th:width} applies again.
\end{proof}

\subsection{Compatibility with a prescribed quantum seed}
There is a further application of the same six positions. In \cite[Definitions 6.3 and 6.9]{GP} a quantum structure is defined on a category already equipped with a weak cluster structure. Consider the additional requirement that specified columns of an external seed be compatible with the categorical forms.

At a current cluster-tilting subcategory $\mathcal T$ let $\mathcal L$ denote its split Grothendieck group, the free abelian group on its indecomposable isomorphism classes, with $[U\oplus V]=[U]+[V]$. In this subsection $e_l=[T_l]$ and $e_l^*$ is the corresponding coordinate function. Let $L:\mathcal L\times\mathcal L\to\ZZ$ be the skew form of a quantum datum. At an exchange $X=T_j$, $Y=X^*$ put $z=[N_X]-[L_X]$ and $z_l=e_l^*(z)$. The compatibility identity of \cite[Lemma 6.5(iii)]{GP} gives
\begin{equation}\label{eq:gpq}
 L(z,-)=2a e_j^*,\qquad a=\dim_k\E(X,Y)>0.
\end{equation}
Indeed the module $M=\E(-,Y)|_{\mathcal T}$ vanishes on the other indecomposables by rigidity after mutation, and $M(X)$ is finite-dimensional by stable Hom-finiteness and nonzero by nonsplitting. The functor $M$ factors through the stable subcategory $\underline{\mathcal T}$ since $\E(P,Y)=0$ for projective $P$. Thus $M$ is a finite-dimensional module on $\underline{\mathcal T}$, to which \cite[Proposition 4.3]{GP} applies. The map $\beta_{\mathcal T}$ in \cite[Proposition 3.59 and Definition 4.1]{GP} takes $[M]$ to the coindex of $Y$ minus its index. From \eqref{eq:pairs} these are $[N_X]-[X]$ and $[L_X]-[X]$, respectively, by taking the alternating sums of the two terms in $\mathcal T$. Thus $\beta_{\mathcal T}[M]=z$ and the right side of the compatibility identity at $[U]$ is $2\dim_k M(U)$.

\begin{prop}\label{prop:gpq}
There is no single weak cluster structure as in \cite[Definition 2.55]{GP} realizing all paths $w_r$ of \eqref{eq:lastrows}, $r\ge1$, from one cluster-tilting subcategory with the following properties. The six positions are distinct nonprojective indecomposables. The same $T_i,T_j$ are retained along all paths. At each endpoint there is an exchange at $j$ and a quantum datum satisfying
\begin{equation}\label{eq:cols}
 L(c_l,-)=d_l e_l^*\qquad(l=i,2),\qquad d_i d_2\ne0.
\end{equation}
Here $c_l\in\mathcal L$ has the six specified coordinates of column $l$ of the mutated matrix. Additional coordinates and the integers $d_l$ may vary with the endpoint.
\end{prop}
\begin{proof}
Take $r\ge1$. Evaluating on the other column and using skew-symmetry gives $d_i b_{i2}=-d_2 b_{2i}$, so $d_i=d_2$ by \eqref{eq:lastrows}. On evaluating \eqref{eq:gpq} at $c_l$ and using \eqref{eq:cols}, we get $-d_l z_l=2a b_{jl}$. Hence $z_2$ is a nonzero integer and
\[
 |z_i|=\frac{a_r}{u_r}|z_2|>2r.
\]

On the other hand, the components $T_i\to X$ of the right approximation $N_X\to X$ are linearly independent in the stable category. A nontrivial dependence gives a split inclusion $T_i\to N_X$ given by a nonzero column of scalars, whose composite with the approximation is zero there. In the stable triangle it factors through $Y$, so $T_i$ is a stable retract of $Y$. This is impossible. In fact the retraction identity lifts to an endomorphism of $T_i$ equal to the identity modulo maps through projective-injectives. These maps belong to the radical since $T_i$ is nonprojective. The lifted composite is invertible, contrary to $Y$ being indecomposable and distinct from $T_i$. Dually the components $X\to T_i$ in the left approximation are stably independent. Thus $|z_i|$ is bounded by the sum of the two stable Hom dimensions between the fixed objects $T_i,T_j$, independently of $r$.
\end{proof}

\subsection{A common coefficient-free example}
\begin{cor}\label{cor:joint}
There is a connected coefficient-free quantum seed whose principal part excludes additive exchange pairs and the cluster structures of Theorem~\ref{th:growth}, and which admits neither a strong quantum additive categorification nor a weak realization \eqref{eq:weak}.
\end{cor}
\begin{proof}
Take disjoint copies of $B_2$, $B_{\rm cyc}$ and $G$, give all vertices in the last two copies weight one, and identify $V$ in the first copy with vertex $1$ in each of the other two. Keep all entries within the copies, with all other entries zero. The resulting matrix $B_\star$ has size $10+3+6-2=17$ and symmetrizer $D_\star$ given by these weights. Make all $34$ positions mutable and put
\[
 J=\begin{pmatrix}B_\star&-I\\ I&0\end{pmatrix},\qquad
 J^{-1}=\begin{pmatrix}0&I\\-I&B_\star\end{pmatrix},\qquad
 D'=\diag(D_\star,D_\star),\qquad \Lambda=-D'J^{-1}.
\]
Block multiplication gives the inverse displayed here and $J^{\mathsf T}D'=-D'J$. Hence $\Lambda$ is skew-symmetric and $J^{\mathsf T}\Lambda=D'$. The added vertices are leaves, so the full graph is connected. Theorems~\ref{th:ten}--\ref{th:growth} and the proof of Corollary~\ref{cor:strong} apply to the indicated principal submatrices.

For the weak realization take the rows $i,j$ of $J^{-1}$ as a degree matrix $Z$. Then $ZJ$ has rows $e_i^{\mathsf T},e_j^{\mathsf T}$, and the update $Z\mapsto ZE$ preserves this identity with the current exchange matrix throughout $w_r$, just before the mutation at $i$. The mutations in $(w_r,i,j)$ restrict to those in $G$ by \eqref{eq:mut}. The degree calculation in Lemma~\ref{lem:triangle} therefore holds in all $34$ coordinates, including the contributions from the extra rows. The same triangles violate \eqref{eq:width}.
\end{proof}

\section{A counting obstruction over every finite field}\label{sec:count}

Let $q=p^f$ be a prime power and set $v=\sqrt q>0$. Let $\mathcal B$ be a
Hom-finite $\mathbb F_q$-linear abelian length category. Write $S_i$, $i=x,b,h_1,h_2,h_3,a,z$, for seven pairwise nonisomorphic simple objects, in this order. For an object $N$ with these possible composition factors, let
$[U]$ record their multiplicities in a subobject $U$ of $N$. We consider
expressions
\begin{equation}\label{eq:weighted}
 \sum_{U\subseteq N}v^{r([U])}X^{h+\widetilde B[U]},
 \qquad h\in\ZZ^{14},\qquad r\colon\ZZ_{\ge0}^7\longrightarrow\ZZ .
\end{equation}
Both $h$ and $r$ may depend on $N$. Each subobject occurs once. The sum
is finite since there are finitely many simple subobjects by Hom-finiteness
and the same argument applies inductively to their quotients in $N$.

\subsection{The variable}
Number the positions from $0$ to $6$. Take \eqref{eq:principal} with
$D=\diag(2,2,2,2,2,1,2)$ and $DB$ skew-symmetric. The nonzero entries
above the diagonal of $B$ are
\[
 b_{01}=b_{16}=2,\qquad b_{0j}=-1,\quad b_{1j}=1\quad(2\le j\le5).
\]
Let $Z$ be the last variable obtained by the mutations
\[
 1,\ 0,\ 2,\ 0,\ 1,\ 3,\ 2,\ 0,\ 4,\ 3,\ 2,\ 5,\ 4,\ 6 .
\]
We calculate with $v$ indeterminate before evaluating at $\sqrt q$.
We shall use the vectors
\[
 g=(-2,0,0,0,0,0,11,0,0,0,0,0,0,0)^{\mathsf T},\qquad
 d=(1,2,1,1,1,2,0)^{\mathsf T}.
\]

\begin{lemma}\label{lem:countslice}
Write $Z=\sum_e c_e(v)X^{g+\widetilde B e}$, where $e\in\ZZ_{\ge0}^7$.
The coefficients are Laurent polynomials in $v$ with nonnegative integral
coefficients. In commuting variables $y=(\xi,\eta,H_1,H_2,H_3,A,\zeta)$,
put $c=v^2+v^{-2}$ and $\ell=v+v^{-1}$. Then
\begin{equation}\label{eq:countslice}
\begin{aligned}
 \sum_{e_x\le1}c_e(v)y^e
   &=1+c\xi\bigg(1+\eta(c+H_1+H_2+H_3+\ell A)\\
   &\hspace{65pt}+\eta^2(1+\ell A+A^2)\prod_{j=1}^3(1+H_j)\bigg).
\end{aligned}
\end{equation}
If $e_x=2$ and $c_e(v)\ne0$, then $e\le2d$ componentwise.
\end{lemma}

\begin{proof}
Here is the computation of the two lowest slices. At a given step let
$C$ be the extended matrix, $T_i$ the current variables including the frozen
ones, and $G$ their commutation form. We write $\Lambda_0$ for the initial form. For $s=\pm1$ set
$r_i=[sC_{ik}]_+$. The summand in \eqref{eq:qex} for this sign, in
increasing order of the factors, is
\[
 v^{\sum_i r_iG_{ki}-\sum_{j<i}r_jr_iG_{ji}}
 \prod_{i=0}^{13}T_i^{r_i}.
\]
Indeed each successive factor contributes the pairing with all preceding
factors, which accounts for the subtracted sum. If $u_i$ is the least
exponent of $T_i$ in lexicographic order, then $G_{ij}=u_i^{\mathsf T}
\Lambda_0 u_j$. To see this, compare the coefficients at $u_i+u_j$ in
$T_iT_j=v^{2G_{ij}}T_jT_i$. Only the two least terms contribute, by
translation invariance of the order.

For example, at the first step the positive column entries are $2,1$
at $0,8$ and the negative entries are $-1,-1,-1,-2,-2$ at
$2,3,4,5,6$. This gives
\[
 T_1 T'_1=v^{-2}T_0^2 T_8+T_2 T_3 T_4 T_5^2 T_6^2 .
\]
Immediately before the last mutation, column $6$ is
$(0,0,0,0,-2,0,0,6,6,2,2,2,4,1)^{\mathsf T}$. The term with
$\zeta$-degree zero thus uses the square of the variable at $4$.

Run the certificate in SageMath with \mbox{\texttt{sage -python count.py}}.
A key $(x,a)$ represents $v^a X^x$. The function \texttt{L} evaluates the
initial form, and \texttt{e(-1)} is the zero vector. To solve $PQ=R$,
take the least keys $(x,a)$ of $P$ and $(y,b)$ of the remainder.
The next term has key $(y-x,b-a-x^{\mathsf T}\Lambda_0(y-x))$ since
the coefficient of the least key of $P$ is one. Each subtraction removes at least
one term and the remaining coefficients stay nonnegative, as checked
below. Multiplication by $P$ verifies each quotient. The frozen coordinates
then give $e$ because the lower block of $\widetilde B$ is the identity.
The final two loops form the two sides of \eqref{eq:countslice} as
coefficient tables. The output is $432$ distinct exponents in $Z$ and $31$
in these two slices.
\end{proof}
\newpage
\noindent\textsc{Certificate for Lemma~\ref{lem:countslice}}\par
\begin{Verbatim}[fontsize=\scriptsize,baselinestretch=0.882,xleftmargin=1em]
from collections import Counter
from itertools import product
I, J = range(7), range(14)
D = (2,2,2,2,2,1,2)
def e(i):
    return tuple(int(i == j) for j in J)
B = [[0]*7 for i in I] + [list(e(i)[:7]) for i in I]
B[0][1] = B[1][6] = 2
for j in range(2,6):
    B[0][j], B[1][j] = -1, 1
for i in I:
    for j in range(i):
        B[i][j] = -D[j]*B[j][i]//D[i]
C = B
def L(x,y):
    return sum(D[i]*(x[i+7]*y[i]-x[i]*y[i+7]-
        x[i+7]*sum(B[i][j]*y[j+7] for j in I)) for i in I)
def mul(P,Q):
    R = Counter()
    for (x,a),c in P.items():
        for (y,b),f in Q.items():
            R[tuple(x[i]+y[i] for i in J),a+b+L(x,y)] += c*f
    return R
def divide(P,R):
    (x,a), Q, W = min(P), Counter(), R.copy()
    assert P[x,a] == 1
    while W:
        y,b = min(W)
        z = tuple(y[i]-x[i] for i in J)
        h = b-a-L(x,z)
        Q[z,h] += W[y,b]
        W.subtract(mul(P,{(z,h):W[y,b]}))
        assert min(W.values()) >= 0
        W = +W
    assert mul(P,Q) == R
    return Q
def pos(x):
    return max(0,x)
T = [{(e(i),0):1} for i in J]
for k in (1,0,2,0,1,3,2,0,4,3,2,5,4,6):
    if k == 6:
        assert [r[6] for r in C] == [0,0,0,0,-2,0,0,6,6,2,2,2,4,1]
    u = [min(P)[0] for P in T]
    R = Counter()
    for s in (1,-1):
        r = [pos(s*C[i][k]) for i in J]
        h = sum(r[i]*(L(u[k],u[i])-
            sum(r[j]*L(u[j],u[i]) for j in range(i))) for i in J)
        W = {(e(-1),h):1}
        for i in J:
            for _ in range(r[i]):
                W = mul(W,T[i])
        R.update(W)
    T[k] = divide(T[k],R)
    C = [[-C[i][j] if k in (i,j) else C[i][j]
          + pos(C[i][k])*pos(C[k][j])-pos(-C[i][k])*pos(-C[k][j])
          for j in I] for i in J]
g, d, A = (-2,0,0,0,0,0,11), (1,2,1,1,1,2,0), Counter()
for (x,h),c in T[6].items():
    a = x[7:]
    assert c > 0 and min(a) >= 0
    assert all(x[i] == g[i]+sum(B[i][j]*a[j] for j in I) for i in I)
    if a[0] == 2:
        assert all(a[i] <= 2*d[i] for i in I)
    if a[0] <= 1:
        A[a,h] += c
F = Counter({((0,)*7,0):1})
for t in (-2,2):
    F[e(0)[:7],t] += 1
    for j in range(-1,4):
        for h in ((-2,2) if j < 0 else (-1,1) if j == 3 else (0,)):
            F[(1,1)+e(j)[:4]+(0,),t+h] += 1
    for a in product(range(2),range(2),range(2),range(3)):
        for h in ((-1,1) if a[3] == 1 else (0,)):
            F[(1,2)+a+(0,),t+h] += 1
assert A == F
print(len({x for x,h in T[6]}),len({a for a,h in A}))
\end{Verbatim}

\begin{proof}[Proof of Theorem~\ref{th:count}]
Suppose $Z$ has the form \eqref{eq:weighted}. Positivity and the zero
subobject show that the least frozen exponent is the frozen part of $h$.
By Lemma~\ref{lem:countslice} this is zero, with unique full exponent $g$,
so $h=g$. Write $n_M(e)$ for the number of subobjects of $M$ of class
$e$. Then
\begin{equation}\label{eq:actualcount}
 n_N(e)v^{r(e)}=c_e(v).
\end{equation}
If $c_e(v)=v^k u$ with $u$ a positive integer prime to $p$, then
$n_N(e)=up^j$ for some integer $j\ge0$. Indeed, squaring the equality
gives $n_N(e)^2=u^2p^{f(k-r(e))}$, and comparison of prime factors
gives the assertion. In particular $n_N(e)=u$ if $p\nmid n_N(e)$.

For a simple object $S$ write $s=|\End(S)|$. This is a power of $q$
since $\End(S)$ is a nonzero finite-dimensional division algebra over
$\mathbb F_q$. If $\Hom(S,M)$ has right dimension $l$ over this ring,
the number of copies of $S$ in $M$ as subobjects is
\begin{equation}\label{eq:linecount}
 (s^l-1)/(s-1).
\end{equation}
Every nonzero map from $S$ is monic and two have the same image precisely
when they differ by an automorphism of $S$. Thus each positive count in
\eqref{eq:linecount} is prime to $p$.

\smallskip
\noindent\emph{Subobjects of class $d$.}
By \eqref{eq:countslice} every nonzero subobject of $N$ contains $S_x$
as a composition factor, so all simple subobjects have type $S_x$.
Their coefficient $c=v^{-2}(q^2+1)$ gives exactly $q^2+1$ such subobjects.
In \eqref{eq:linecount} we have $s\ge q$ and $1+q+q^2>1+q^2$, whence
$l=2$ and $s=q^2$. In particular the socle, the sum of the simple
subobjects, is $S_x^2$.

For each simple subobject $R$, the subobjects containing $R$ with
$x$-multiplicity one are closed under sums. Indeed
$[U+V]+[U\cap V]=[U]+[V]$ and the intersection contains $R$.
Finite length gives a largest such subobject $E_R$. All these classes
are bounded above by $d$ by \eqref{eq:countslice}. Thus at most one
subobject of class $d$ contains $R$. Since $c_d(v)=c$, there are at
least $q^2+1$ subobjects of class $d$. Each has a unique simple
subobject, as two distinct ones would give $x$-multiplicity at least
two. It follows that $[E_R]=d$ for every $R$.

Any two distinct $E_R$ have zero intersection, as a nonzero intersection
would contain a simple subobject. Fix two of them, $E$ and $F$.
Their sum contains the socle. Adding any $E_R$ to $E\oplus F$ leaves
the $x$-multiplicity equal to two, since the intersection contains $R$.
Lemma~\ref{lem:countslice} bounds the resulting class by $2d$, already
attained by $E\oplus F$. Hence $E_R\subseteq E\oplus F$ for all $R$.
Each third such subobject projects injectively to both factors and the
lengths agree, so all the $E_R$ are isomorphic. Those different from
$F$ project isomorphically onto $E$, hence are graphs of maps $E\to F$. Conversely each graph has class $d$, so by the preceding count it is one of the $E_R$. Consequently
\[
 |\End(E)|=|\Hom(E,F)|=q^2.
\]
A nonzero endomorphism of $E$ has zero kernel, since a nonzero kernel
would have $x$-multiplicity one and the image would have $x$-multiplicity zero.
By finite length it is invertible. Thus $\End(E)$ is a division ring.
Every subobject of $N$ of $x$-multiplicity one lies in a unique $E_R$,
whence $n_N(e)=(q^2+1)n_E(e)$ for $e_x=1$.

\smallskip
\noindent\emph{Lines in two subquotients.}
Write $R$ for the simple subobject of $E$. Let $B_0$ be the sum in $E$
of all subobjects supported on $x,b$. It has class $(1,2,0,0,0,0,0)$,
since this class occurs and $[E]=d$. The subobjects of class $[R]+[S_b]$
are precisely the inverse images of simple subobjects in $B_0/R$.
Likewise every subobject of class $[B_0]+[S_a]$ contains $B_0$, since
its sum with $B_0$ has the same class. Thus these are the inverse images
of the $S_a$-subobjects of $E/B_0$. The corresponding coefficients in
\eqref{eq:countslice} are $c^2=v^{-4}(q^2+1)^2$ and $c\ell=v^{-3}(q^2+1)(q+1)$. Removing the factor
$q^2+1$ from the counts and applying \eqref{eq:actualcount} and
\eqref{eq:linecount} gives $q^2+1$ and $q+1$ lines, respectively. In each case the number exceeds one, hence the socle contains at least two copies of the corresponding simple. Each has multiplicity two. Hence
\[
 B_0/R\simeq S_b^2,\qquad |\End(S_b)|=q^2,\qquad |\End(S_a)|=q .
\]
The division ring $\End(S_b)$ is a field, since an algebra of
dimension two over $\mathbb F_q$ is spanned by $1$ and one more element.

For each $h_j$ there is a unique subobject $U_j\subseteq E$ of class
$[R]+[S_b]+[S_{h_j}]$. Existence follows from \eqref{eq:countslice}.
The intersection of two candidates contains $R$ and has $h_j$-multiplicity
one, since $[E]_{h_j}=1$. The class $[R]+[S_{h_j}]$ is absent, so the
intersection equals both candidates. Now $U_j\cap B_0$ has class
$[R]+[S_b]$, since $B_0$ already contains both copies of $S_b$.
The lines $(U_j\cap B_0)/R$ are distinct. Otherwise the sum of two
corresponding $U_j$ would have $b$-multiplicity one and contain both
leaf types, contrary to \eqref{eq:countslice}.

Every automorphism of $E$ preserves $R,B_0$ and each $U_j$ and hence
fixes these three lines in $B_0/R$. By postcomposition it acts linearly on the two-dimensional space $\Hom(S_b,B_0/R)$ over $\End(S_b)$. Choose a nonzero vector on each of the first two lines. In this basis the matrix is diagonal. The third line
has both coordinates nonzero, forcing the diagonal entries to agree.
Thus every line is fixed. Choose $U\subseteq E$ of class
$[R]+[S_b]+[S_a]$. Again $(U\cap B_0)/R$ is a line. It determines $U$,
since two distinct choices with the same line would have sum of class
$[R]+[S_b]+2[S_a]$, absent from \eqref{eq:countslice}. Therefore $U$
and $U\cap B_0$ are invariant under all endomorphisms of $E$, as each
nonzero one is invertible. The induced unital map
\[
 \End(E)\longrightarrow \End\bigl(U/(U\cap B_0)\bigr)\simeq\End(S_a)
\]
is injective because the source is a division ring. This contradicts
$q^2>q$.
\end{proof}

\enlargethispage{1.25\baselineskip}\begingroup
\linespread{0.915}\selectfont
\endgroup

\begin{thebibliography}{BMRRT06\hspace{.5em}}
\bibitem[BIRS09]{BIRS}
A.~B. Buan, O. Iyama, I. Reiten and J. Scott,
\emph{Cluster structures for $2$-Calabi--Yau categories and unipotent groups},
Compos. Math. \textbf{145} (2009), 1035--1079.
\bibitem[BKT14]{BKT}
P. Baumann, J. Kamnitzer and P. Tingley, \emph{Affine Mirkovi\'c--Vilonen polytopes}, Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{120} (2014), 113--205.
\bibitem[BMRRT06]{BMRRT}
A.~B. Buan, R. Marsh, M. Reineke, I. Reiten and G. Todorov,
\emph{Tilting theory and cluster combinatorics},
Adv. Math. \textbf{204} (2006), 572--618.
\bibitem[BMV10]{BMV}
A.~B. Buan, R. Marsh and D.~F. Vatne,
\emph{Cluster structures from $2$-Calabi--Yau categories with loops},
Math. Z. \textbf{265} (2010), 951--970.
\bibitem[BZ05]{BZ}
A. Berenstein and A. Zelevinsky, \emph{Quantum cluster algebras}, Adv. Math. \textbf{195} (2005), 405--455.
\bibitem[CC06]{CC}
P. Caldero and F. Chapoton, \emph{Cluster algebras as Hall algebras of quiver representations},
Comment. Math. Helv. \textbf{81} (2006), 595--616.
\bibitem[CK06]{CK}
P. Caldero and B. Keller, \emph{From triangulated categories to cluster algebras. II},
Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{39} (2006), 983--1009.
\bibitem[CT26]{CT}
Wen Chang and QuanYu Tang, \emph{Obstructions to Jacobi-finiteness of quivers with potentials}, \arxiv{2609.11200} (2026).
\bibitem[CXX23]{CXX}
Z. Chen, J. Xiao and F. Xu, \emph{The multiplication formulas of weighted quantum cluster functions}, SIGMA \textbf{19} (2023), Paper No.~097, 60 pp.
\bibitem[Dem10]{GSP}
L. Demonet, \emph{Mutations of group species with potentials and their representations. Applications to cluster algebras}, \arxiv{1003.5078} (2010).
\bibitem[Dem11]{Dem}
L. Demonet, \emph{Categorification of skew-symmetrizable cluster algebras},
Algebr. Represent. Theory \textbf{14} (2011), 1087--1162.
\bibitem[Dem17]{HDR}
L. Demonet, \href{https://www.math.nagoya-u.ac.jp/~demonet/recherche/habilitation.pdf}{\emph{Combinatorics of mutations in representation theory}},
habilitation memoir, Universit\'e de Caen, 2017.
\bibitem[Fei26]{Fei}
J. Fei, \emph{Ramified quivers with potentials, monodromy characters, and cluster bases I},
\arxiv{2610.09868} (2026).
\bibitem[FGL21]{FGL}
C. Fu, S. Geng and P. Liu, \emph{Cluster algebras arising from cluster tubes I: integer vectors},
Math. Z. \textbf{297} (2021), 1793--1824. Earlier version, \arxiv{1801.00709v3} (May 16, 2018).
\bibitem[FIL21]{FIL}
S. Fomin, K. Igusa and K. Lee, \emph{Universal quivers},
Algebr. Comb. \textbf{4} (2021), 683--702.
\bibitem[FZ02]{FZ}
S. Fomin and A. Zelevinsky, \emph{Cluster algebras I: foundations},
J. Amer. Math. Soc. \textbf{15} (2002), 497--529.
\bibitem[GP25]{GP}
J.~E. Grabowski and M. Pressland, \emph{Cluster structures via representation theory: cluster ensembles, tropical duality, cluster characters and quantisation}, \arxiv{2411.11633v2} (2025).
\bibitem[LZ16]{LZ}
D. Labardini-Fragoso and A. Zelevinsky, \emph{Strongly primitive species with potentials I: mutations},
Bol. Soc. Mat. Mex. (3) \textbf{22} (2016), 47--115.
\bibitem[Ngu14]{Ngu}
B. Nguefack, \emph{A non-simply-laced version for cluster structures on $2$-Calabi--Yau categories}, J. Pure Appl. Algebra \textbf{218} (2014), 1443--1457.
\bibitem[NP19]{NP}
H. Nakaoka and Y. Palu, \emph{Extriangulated categories, Hovey twin cotorsion pairs and model structures}, Cah. Topol. G\'eom. Diff\'er. Cat\'eg. \textbf{60} (2019), 117--193.
\bibitem[Pal08]{Palu}
Y. Palu, \emph{Cluster characters for $2$-Calabi--Yau triangulated categories},
Ann. Inst. Fourier (Grenoble) \textbf{58} (2008), 2221--2248.
\bibitem[Pla11]{Pla}
P.-G. Plamondon, \emph{Cluster characters for cluster categories with infinite-dimensional morphism spaces},
Adv. Math. \textbf{227} (2011), 1--39.
\bibitem[Pre23]{Pre}
M. Pressland, \emph{A categorification of acyclic principal coefficient cluster algebras}, Nagoya Math. J. \textbf{252} (2023), 769--809.
\bibitem[Qin12]{Qin}
F. Qin, \emph{Quantum cluster variables via Serre polynomials}, J. Reine Angew. Math. \textbf{668} (2012), 149--190.
\bibitem[Rup15]{Rup}
D. Rupel, \emph{Quantum cluster characters}, Trans. Amer. Math. Soc. \textbf{367} (2015), 7061--7102.
\bibitem[Wu26]{Wu}
Y. Wu, \emph{Group actions on relative cluster categories and Higgs categories},
Nagoya Math. J. \textbf{261} (2026), e32.
\end{thebibliography}
\end{document}